\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm,top=25mm,bottom=25mm,headheight=14pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage{xcolor,booktabs,fancyhdr}
\definecolor{ink}{HTML}{153652}
\definecolor{teal}{HTML}{00695F}
\usepackage[colorlinks=true,linkcolor=teal,citecolor=teal,urlcolor=teal,pdfauthor={Wang Mite},pdftitle={Explicit integer polynomial parametrizations of sums of cubes with any number of ordered factors},pdfsubject={Number theory. Preprint, version 1, 16 December 2026}]{hyperref}
\hypersetup{bookmarksnumbered=true,bookmarksopen=true,bookmarksopenlevel=1,
 pdfkeywords={Diophantine equations, sums of cubes, polynomial parametrizations, integral points, ordered factors, elliptic curves}}
\newcommand{\guideblock}[1]{\par\addvspace{5pt}{\color{ink}\sffamily\bfseries #1\par}\nobreak}
\newcommand{\guideitem}[2]{\noindent\makebox[2.2em][r]{\ref{#1}\hspace{.8em}}\hyperref[#1]{#2}\nobreak\hspace{.8em}\dotfill\hspace{.8em}\pageref{#1}\par}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}

\theoremstyle{remark}

\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}

\newcommand{\F}{\mathbb F}
\DeclareMathOperator{\ord}{ord}

\begin{document}
\thispagestyle{plain}
\begin{center}
{\small\sffamily\color{teal}\textbf{NUMBER THEORY}\qquad PREPRINT\quad VERSION 1\quad $\cdot$\quad 16 DECEMBER 2026}\\[12pt]
{\LARGE\bfseries\color{ink}Explicit integer polynomial parametrizations of\\[4pt]sums of cubes with any number of ordered factors\par}
\vspace{9pt}
{\large Wang Mite}
\end{center}
\begin{abstract}
For fixed $n\ge1$ and $k\ge2$ we give explicit integer polynomial maps covering all ordered solutions of $x_1^3+\cdots+x_n^3=M_1\cdots M_k$. Existence follows from Bogdan Grechuk's Theorem~B and Corollary~1.2. We give input counts and recover the individual factors, including repeated, negative and zero factors. For $n\ge6$ each map uses $\binom{k+2}{3}+k+3n+5$ free integers. For three cubes we construct a single two-factor map with 61 inputs and use it to obtain four maps with at most 141 inputs each for three factors. A reversible change of variables separates common primes other than 3. Three polynomial maps handle primitive classes modulo any fixed power $3^s$ with $s\ge2$.
\end{abstract}

\section{The ordered product problem}\label{allprodsec}
Put $C_n(X)=\sum_{j=1}^n x_j^3$ and
\[
  \mathcal Y_{n,k}=\{(X,M_1,\ldots,M_k)\in\Z^{n+k}: C_n(X)=M_1\cdots M_k\}.
\]
A \emph{polynomial cover} is a finite family of maps with integer polynomial coordinates whose images on unrestricted integer inputs have union exactly the indicated set. All $n+k$ entries are outputs. Recovery means finding a preimage of a given ordered tuple.

\begin{thm}[Explicit maps and recovery]\label{allproducts}
For every fixed $n\ge1$ and $k\ge2$ there is a polynomial cover of $\mathcal Y_{n,k}$ with a terminating recovery procedure. With $L=\binom{k+2}{3}$, the following numbers of free integers per map suffice.
\begin{center}
\begin{tabular}{@{}lrrr@{}}\toprule
Cubes $n$ & $k=2$ & $k=3$ & General $k\ge3$\\
\midrule
$1$ &4&10&$L$\\
$2$ &10&19&$L+3k$\\
$3$ &43&141&$L+64(k-1)+3$\\
$4$ &19&26&$L+k+13$\\
$5$ &18&25&$L+k+12$\\
$n\ge6$ &$3n+11$&$3n+18$&$L+k+3n+5$\\
\bottomrule
\end{tabular}
\end{center}
For three cubes, two factors admit three maps with 43 inputs each or one with 61 inputs. Three factors admit one map with 138 inputs and three with 141 inputs each.
\end{thm}

\phantomsection\label{prioruse}\paragraph{Prior result and contribution.}
In Bogdan Grechuk's \cite[\href{https://hexagonmath.org/pdf/2610.00569v3\#page=3}{Theorem~B and Corollary~1.2}]{gre}, set $\kappa=1$, $r=k-1$, $z=M_k$, $x_i=M_i$, $e_i=1$ and $F=C_n$ in disjoint variables. The exponent product is one, so his condition (1.6) is automatic. This already gives existence for all $n,k$ above, including zero factors. See also \cite[\href{https://hexagonmath.org/pdf/2610.00569v3\#page=15}{Lemma~6.2 and \S6.2}]{gre} for successive division and the prescribed quotient at a zero factor. Our contribution is the explicit construction, the bounds in the table and the recovery arguments. No optimality is claimed.

\clearpage
\pdfbookmark[1]{Guide to the sections}{guide}
\begingroup
\noindent{\Large\color{ink}\bfseries Guide to the sections}\hfill {\small\color{ink}Page}\par
\fontsize{10.35}{13.4}\selectfont\parindent=0pt
\guideblock{I\quad Two ordered factors}
\guideitem{allprodsec}{The product theorem and the zero factors}
\guideitem{prodcommon}{Content and a common product construction}
\guideitem{prodfour}{Local seeds for four and for six or more entries}
\guideitem{prodfive}{A nine-parameter local seed for five entries}
\guideitem{prodsmall}{One and two entries, and auxiliary three-entry formulas}
\guideblock{II\quad Three cubes and an alternative inverse}
\guideitem{tripleprod}{Three cubes with two ordered factors}
\guideitem{triplemap}{A marked point and a division-free map}
\guideitem{tripleprime}{A quadratic point and the correcting prime}
\guideitem{tripleend}{Splitting the algebra, recovery and checks}
\guideitem{compact54}{Three maps with 43 inputs or one map with 61 inputs}
\guideitem{alternatives}{Recovery without factorization}
\guideblock{III\quad Any fixed number of ordered factors}
\guideitem{manytools}{Distributing the cubic content}
\guideitem{manysplit}{Splitting the two-factor formulas}
\guideitem{manythree}{Three cubes with several ordered factors}
\smallskip
\hyperref[status]{Verification and acknowledgements}\enspace\pageref{status}\qquad
\hyperref[bib]{References}\enspace\pageref{bib}
\endgroup

\paragraph{Proof of Theorem~\ref{allproducts}.}
Write $\mathcal Y_n=\mathcal Y_{n,2}$, with factors $M,N$. For $n\ge4$, Section~\ref{prodcommon} adds $n+4$ inputs to a seed satisfying \eqref{seedprod}. Sections~\ref{prodfour} and~\ref{prodfive} supply seeds with $11,9,2n+7$ inputs for $n=4,5,\ge6$, respectively. Section~\ref{prodsmall} treats $n=1,2$. For $n=3$ use Theorem~\ref{compactthm}, which compresses Theorem~\ref{threeprodthm}. Section~\ref{alternatives} gives alternatives. Sections~\ref{manytools}--\ref{manythree} prove the bounds for $k\ge3$. The indices are finite for fixed $n,k$. In particular, enumeration in increasing input height always terminates for a solution. We make no general time bound.

Write $C=C_n$ and $B(U,V)=\sum U_i^2V_i$. A \emph{chart} is a map with fixed index. Only recovery may require factorization or search. For $n\ge6$ we use the local result in \cite[Theorem~32]{zeros}. No global zero-sum cover is needed. Recovering a tuple with a zero factor does not force that factor to vanish on all inputs.

\subsection{A reversible move at zero factors}
For $n=2$ or $n\ge4$ the final step uses a fixed $j\in\{0,1\}$ and $\mathbf1=(1,\ldots,1)$.
\[
 X=Y+jN\mathbf1,\qquad M=A+j\sum_i(Y_i^2+Y_iX_i+X_i^2),\qquad \text{with }N\text{ unchanged}.
\]
The difference of cubes gives $C(X)=MN$ if $C(Y)=AN$. In recovery take $j=0$ if $M\ne0$ and $j=1$ if $M=0$ and $(X,N)\ne0$. Subtract $jN\mathbf1$ from $X$ and the displayed correction from $M$. For $j=1$ this gives $A<0$ by positive definiteness. For instance $(3,4,5,-6)$ with $M=N=0$ gives $Y=X$ and $A=-258$. At the all-zero tuple take $j=0$.

\clearpage
\section{Content and a common product construction}\label{prodcommon}
Assume $A\ne0$, $Y\ne0$. Write $d=\gcd_i Y_i>0$. Prepare
\[
 r=\gcd(A,d^3),\quad d_1=\gcd(d,r),\quad d_2=\gcd(d,r/d_1),\quad d_3=r/(d_1d_2).
\]
At each prime distribute the order of $r$ successively into three slots of capacity $\ord_p d$. Thus $d_3\mid d_2\mid d_1\mid d$. Take $b=d_1/d_2$, $c=d_2/d_3$, $D=d_3$. In the forward direction these are three free inputs, with
\[
 a=bcD,\qquad r=bc^2D^3,\qquad q=b^2c,\qquad a^3=rq.
\]
In recovery $a=d_1$. Put $Z=Y/a$, $m=A/r$. Then $q C(Z)=mN$. If $p\mid m$ all three slots for $p$ are full, so $p\nmid q$ and at least one $Z_i$ is a unit at $p$. Thus $m\mid C(Z)$ and $\gcd(m,Z_1,\ldots,Z_n)=1$. This local primitivity saves one input compared with extracting all of $d$. Once a map hits $(Z,m)$ with $C(Z)=mJ$, use
\[
                 (Y,A,N)=(aZ,rm,qJ).
\]
Equality of $Y,A$ forces the prescribed $N$ because $A\ne0$. Zero $Y$ with nonzero $A$ forces $N=0$ and can use $a=r=q=1$, $m=A$, $Z=0$.

\paragraph{Seed condition for $n\ge4$.}
Suppose a finite collection of polynomial maps $U$ has $C(U)=0$ identically and attains every class $P\bmod L$ with
\begin{equation}\label{seedprod}
 L\ge1,\qquad \gcd(L,P_1,\ldots,P_n)=1,\quad L\gcd(3,L)\mid C(P).
\end{equation}
Take $H$ and $n$ integers $w_i$ freely. For $V$ in the table write $E=B(U,V)+hB(V,U)$.
\[
 \begin{array}{c|c|c|c|c}
 \text{row}& m& h& V & J\\\hline
 1&H&H&w&3E+h^2 C(V)\\
 3&3H&H&(w_1,\ldots,w_{n-1},3w_n-\sum_{i<n}w_i)&E+h^2 C(V)/3\\
 9&9H&3H&w&E+3H^2 C(V)
 \end{array}
\]
Set $Z=U+hV$. Expansion gives $C(Z)=mJ$. In row 3 compute $C(V)/3=9w_n^3-\sum_i s_iV_i(s_i+V_i)$ with $s_i=\sum_{k<i}V_k$. This is coefficientwise integral. All rows allow $H=0$ in the forward direction.

\paragraph{Inverse.}
Use rows 1, 3, 9 according as $3\nmid m$, $3\parallel m$, $9\mid m$. With $h=m/\gcd(3,m)$ the vector $Z$ meets \eqref{seedprod} at $L=|h|$. Choose a seed and recover $V=(Z-U)/h$. In row 3, $3\nmid h$ and $C(Z)\equiv C(U)\equiv0\bmod3$ force $3\mid\sum V_i$. Hence $w_n=\sum V_i/3$ is integral. For $Y=0$ use row 1, $U=w=0$, $H=A$. The seed count increases by $n+4$, accounting for $b,c,D,H$ and the $n$ entries of $w$. The choice of the final shear, the row number and any permutation are fixed indices. The entries of $w$ remain free.

\section{Local seeds for four and for six or more entries}\label{prodfour}
\subsection{Four entries, including bad reductions}\label{prod4local}
For $T=(a,b,c)$ put $P=a^2+ab+b^2$, $Q=P-3c(a+b-c)$ and
\[
 F(T)=Q(a,c,-b,-c)+P(c,c-a,-c,b-c).
\]
Direct expansion gives $C_4(F)=0$. This is the cubic in \cite[\S3, (5)]{wang}. Take three free pairs $(r_i,s_i)$ with $d_i=r_i^2+r_i s_i+s_i^2$, write $D=d_1d_2d_3$, $E_i=\prod_{j\ne i}d_j$, and form
\[
 L_1=(r_1,s_1,0),\quad L_2=(r_2,s_2,r_2+s_2),\quad L_3=(r_3,r_3,-s_3),\quad W=\sum E_iL_i.
\]
With three further inputs $Z'$ and two scalars $t,k$, take $U=k F(DZ'+tW)/D$ and undo a cyclic ordering of the last three coordinates. This is polynomial. Indeed $F(L_i)=d_i K_i$ where the three $K_i$ are, in the corresponding pair,
\[
 (r,-r,-s,s),\quad(2r+s,r+2s,-r-2s,-2r-s),\quad 3(r,-r-s,-r,r+s).
\]
Remove $D$ before evaluation. Pure terms use $E_i^3d_i/D=E_i^2$, mixed terms use $E_i^2E_j/D=E_i d_l$ for distinct $i,j,l$, and $E_1E_2E_3/D=D$. Terms involving $Z'$ already contain $D$. The identity persists even when $D=0$.

\paragraph{Local recovery.}
Given \eqref{seedprod}, work at each $p^e\parallel L$. When $3\mid L$ order $(x,y,z,w)$ so $3\mid x+y$ and $3\nmid x+z$. This is possible cyclically since the cubes modulo 9 are $0,\pm1$ and the signs balance. Keep this same order at every prime. A unit coordinate lifts the point to an exact $p$-adic zero by successive corrections at precision $p^i$. The change divided by $p^i$ has linear coefficient $3x_j^2$ modulo $p$, using $3p^i$ and $x_j^2$ at $p=3$.

Set $u=x+z$, $v=-y-w$, $H=u^2+uv+v^2$, $A=(u+v)x-vy$, $G=vx+uy$, $T_0=(A,A-H,G)$. Direct multiplication gives $uP(T_0)=vQ(T_0)$ on the cubic when $H\ne0$. Indeed, the vector $u(a,c,-b,-c)+v(c,c-a,-c,b-c)$ at $T_0$ is $H(x,y,z,w)$, and its cube sum is $H(a-b)(uP-vQ)$. Thus $F(T_0)$ points along the target wherever nonzero. One can demand $H F_j(T_0)\ne0$ for the chosen unit slot $j$. These are nonzero functions on the irreducible cubic (test $(3,4,5,-6)$). Projecting away the unit slot, the product over the three possible roots of its cubic is a nonzero polynomial in the three free coordinates. Thus it cannot vanish on an entire open box. Enumerating lifts to increasing precision suffices. In particular the product has degree at most 24, so 25 successive translates by $p^e$ per free coordinate suffice in characteristic zero.

Divide $T_0$ by its common $p$-power to get primitive $T=(a,b,c)$, and let $p^s$ be the content of $F(T)$. At 3, $u\equiv v\not\equiv0\bmod3$ gives $\ord_3 H=1$, $3\mid A,G$. Hence $a-b$ and $P$ are units, so $s=0$.

\subsection{Removing the local content}\label{prod4content}
If $s=0$, use $d_i=1$ from pairs $(1,0)$, $t=0$, $Z'=T$ and scale by a unit $k$. Otherwise $p\ne3$. The sums in positions $(1,3)$ and $(2,4)$ of $F$ are $(a-b)Q$ and $-(a-b)P$. We show $T\equiv L_i\bmod p^s$ for some $i$, with $p^s\mid d_i$.

If $a-b$ is a unit then $P,Q\equiv0\bmod p^s$. Thus $p^s\mid c(a+b-c)$. Both factors cannot vanish modulo $p$, since that would force $a=b=c=0$ there. Take the first or second pair $(a,b)$ accordingly. Otherwise at least one of $P,Q$ is a unit, by reduction at $a=b$ and primitivity. Then $p^s\mid a-b$. Setting $b=a$ gives the first two entries $3(a^2-ac+c^2)(a,c-a)$. One of $a,c-a$ is a unit. Use pair three $(a,-c)$.

In each case $2r_i+s_i$ is a unit, since a primitive zero of the norm modulo $p\ne3$ cannot have $2r_i+s_i=0$ there. Add $p^s$ to $r_i$ if necessary to make $\ord_p d_i=s$. Use $(1,0)$ in the other two slots, so $W\equiv T\bmod D$ locally. Put $t=1$, $Z'=(T-W)/D$. The primitive vector $F(T)/D$ is a unit multiple of the lifted point. Choose $k$ to undo this unit. Reduction of all eleven inputs and the Chinese remainder theorem now give \eqref{seedprod}. In the algorithm one retains at least $e$ digits after both content divisions. Nonvanishing on the open box proves termination. A faster attempt with fewer digits may always be accepted after checking the output directly.

\subsection{Six or more entries}\label{prod6local}
We state the precise local input from \cite[\href{https://mandolin.github.io/mandolin-maths-base/multicubes/multicubes-v1.27-en.pdf\#page=59}{Theorem~32}]{zeros} and give the resulting seed. Using weights $v=(v_1,v_2,v_3)$, a skew $3$-by-$3$ matrix $K$, three first entries and $n-6$ singletons, set the three pair sums of $X$ to $K(v_1^2,v_2^2,v_3^2)^t$. Put
\[
 V=(v_1,-v_1,v_2,-v_2,v_3,-v_3,0,\ldots,0),\qquad
 \Phi=3B(X,V)X-C(X)V.
\]
Since $B(V,X)=C(V)=0$, this gives $C(\Phi)=0$. Define $T_A X=B(A,X)X-B(X,A)A$. For $C(A)=0$,
\[
 C(T_A X)=B(A,X)^3C(X),\qquad T_A(T_A X)=B(A,X)^3X.
\]
With two independent blocks put $J=T_{\Phi_1}\Phi_2$. For each prime $p$ and each primitive $P\in\Z_p^n$ with $C(P)=0$, the cited theorem supplies local integral inputs with $J=\lambda P$ where $0\le\ord_p\lambda\le14$ at $2,3$ and $\ord_p\lambda=0$ elsewhere. Take
\begin{equation}\label{liftJ}
 U=g\{J(b)/d+[J(b+dz)-J(b)]/d\},\quad d\mid 6^{14},\ d>0.
\end{equation}
Here $b$ is a fixed centered residue vector modulo $d$ with $d\mid J(b)$ componentwise. The second quotient is expanded by multiplication of pairs $(a,x)(b,y)=(ab,ay+bx+dxy)$.

To verify \eqref{seedprod}, let $p^e\Vert L$. A unit coordinate allows a lift of the class to an exact local zero. Indeed, at precision $k\ge e$, changing this coordinate $u$ by $p^kt$ changes $C$ by $3u^2p^kt$ modulo $p^{k+1+\ord_p3}$. The extra factor at $3$ in \eqref{seedprod} starts the induction there. For each lift take $\lambda$ as above and let $d$ be the product of $p^{\ord_p\lambda}$ over these primes. Match the raw inputs modulo $p^{e+\ord_p d}$, then choose $g$ to undo the local unit $\lambda/d$. The Chinese remainder theorem proves \eqref{seedprod}. The $2n+7$ inputs give $3n+11$ after Section~\ref{prodcommon}.

\section{A nine-parameter local seed for five entries}\label{prodfive}
This section establishes \eqref{seedprod} for $n=5$. Its role is to obtain the eighteen-parameter maps into $\mathcal Y_5$. The local conclusion allows us to prescribe the input to the final correction modulo a given integer. It leaves the exact integral zero-sum problem in five variables open.

\subsection{The seed and its local inverse}
Here the coordinates are numbered $0$ to $4$. For a permutation $I$ write $X[I]=(X_{I_i})_i$. Set
\[
\begin{aligned}
 x&=1+2u,\quad y=36x^2v^3,\quad Z=(6xv,u+y,u+1-y,-u-1-y,-u+y),\\
 A_b&=(0,1,-1,b,-b),\qquad H_k=(1,0,k,-1,-k),\\
 f(u,v,b,k)&=T_{A_b}T_{H_k} Z,\quad \pi=(2,0,3,4,1),\\
 J(\alpha,\beta)&=T_{f(\alpha)[\pi]} f(\beta),\quad e=(0,0,0,0,0,0,0,-1),\quad
 \nu(z,t)=J(e+tz)/t .
\end{aligned}
\]
The last four entries of $Z$ have sum zero and their three sums on pairs $(1,2),(1,4),(2,4)$ are $x,2y,1$. Their cubes therefore sum to $-6xy=-(6xv)^3$, so $C(Z)=0$. Since $J(e)=0$, remove $t$ by pair multiplication as in Section~\ref{prod4content}, including at $t=0$. Then $C(\nu)=0$. Return $U$ with $U[I]=\nu$ for one of
\[
 (0,4,3,1,2),\quad(1,3,0,2,4),\quad(2,0,4,1,3),\quad(3,2,4,0,1),\quad(4,1,3,2,0).
\]

\paragraph{Local test.}
Lift as in Section~\ref{prod4local}. Denote the permuted point by $P$. Seek $\alpha,b$ such that, with $A=f(\alpha)[\pi]$, $Q=T_A P$ and $U'=T_{A_b}Q$, the two factors $B(A,P)$ and $B(A_b,Q)$ are units. Write $U'$ as $U$ temporarily, and put
\[
 S=\sum U_i,\quad a=U_0+U_3,\quad c=U_2+U_4,\quad j=S-U_0,\quad W=2(S-a)-c .
\]
Require $cj$ to be a unit. Seek a nonzero simple root $X$ modulo $p$ with $a+ck^2$ a unit in
\begin{equation}\label{rootprod}
 X^2-WX+S^3/(3c)=0,\qquad k=(X-U_1-U_2)/j.
\end{equation}
At $p=2,3$, $p\mid S$, so use $X=W$ modulo $p$. Lift by the simple-root rule.
Then $Z'=U+jH_k=(S,U_1,X-U_1,a-S,c-X+U_1)$ has last four entries of sum zero and sums $X,W-X,c$ on those same pairs. Equation \eqref{rootprod} gives $C(Z')=0$, hence $T_{H_k}U=(a+ck^2)Z'$ by expansion and $j$ a unit. The three pair sums give
\[
 Z'=cZ\left((X/c-1)/2,S/(6X)\right).
\]
Both inputs are integral locally, also at 2 and 3. Applying the identity for $T^2$ twice shows that with these inputs and $b,k$ in $\beta$, $J(\alpha,\beta)=\lambda P$ for a unit $\lambda$. Take $t=\lambda$, $z=((\alpha,\beta)-e)/\lambda$ and combine by Chinese remaindering.

\paragraph{Finite part.}
At 2 and 3 normalize the first nonzero coordinate over the residue field to one and impose $C=0$ modulo 2 and 9 respectively. At 3 cubes modulo 9 depend only on residues modulo 3. These yield 15 and 25 projective classes. The \href{https://mandolin.github.io/mandolin-maths-base/multicubes/products/products-v1.0.zip}{verification program} \texttt{verify5.py} tests all 375 pairs for a common permutation, then tests every projective zero for each prime from 5 to 71 in fixed order. All $1\,651\,446$ latter tests pass. For each point at primes above 3 try $\alpha$ in $(0,1,-1,2,-2)^4$ and all $b$ modulo $p$, testing both roots. For 2 and 3 use all field inputs. Scaling preserves the test. Each class for a prime above $3$ is checked in a single coordinate order. Any fixed permutation chosen for $2$ and $3$ preserves the set of classes to be checked at the other primes. If only one of $2,3$ divides $L$, fill the missing class by any one of its representatives. Thus the chosen order works simultaneously. For reproduction, the numbers of classes checked at the primes above $3$ are
\begin{center}\small
\begin{tabular}{@{}rr@{\hspace{2.9em}}rr@{\hspace{2.9em}}rr@{}}\toprule
$p$ & Classes & $p$ & Classes & $p$ & Classes\\\midrule
5 & 156 & 23 & 12720 & 47 & 106080\\
7 & 435 & 29 & 25260 & 53 & 151740\\
11 & 1464 & 31 & 31404 & 59 & 208920\\
13 & 2055 & 37 & 50025 & 61 & 231069\\
17 & 5220 & 41 & 70644 & 67 & 303645\\
19 & 7905 & 43 & 79680 & 71 & 363024\\
\bottomrule
\end{tabular}
\end{center}

\subsection{Primes at least 73}
On the smooth projective cubic $C=0$ take the open $\Omega$ where the total sum is nonzero, normalize it to one and write the point as $Y=(x,y,z,u,v)$. Put
\[
 a=y+z,\quad b=u+v,\quad J_0=a(y-z)^2+b(u-v)^2=-(4x^3+a^3+b^3)/3 .
\]
Require $ab(a+b)J_0(J_0-ab(a+b))\ne0$.

\paragraph{The second center.}
For any $Q$ in this open use its normalized representative $Y$. Vary the intermediate point on the smooth conic
\[
 ad^2+bg^2=J_0,\qquad U=(x,(a+d)/2,(a-d)/2,(b+g)/2,(b-g)/2).
\]
When $d\ne y-z$, $U-Y$ is a nonzero multiple of $A_\ell$ for some $\ell$. Then $B(U-Y,Y)\ne0$. Otherwise the change in the two differences is isotropic for $\langle a,b\rangle$ and orthogonal to a vector of nonzero norm, which is impossible in dimension two. Hence $T_{A_\ell}Y$ is proportional to $U$ with nonzero multiplier. The remaining tests are unchanged under scaling.

Here $S=1$, $j=a+b$, $2c=a+b-d-g$. Use the discriminant $\Delta=W^2-4/(3c)$ of \eqref{rootprod}. At $c=0$ one has $(a+b)(d-b)^2+ab(a+b)=J_0$, giving two distinct simple zeros of $c$, thus simple poles of $\Delta$. At the two geometric points at infinity $c$ has simple poles since $a+b\ne0$ and $W$ has at most simple poles. Any poles of $\Delta$ there are double. Its pole degree is at most six. Its simple poles show that the double cover $q^2=\Delta$ is geometrically irreducible. There are at most eight branch points, so Riemann--Hurwitz \cite[Tag 0C1B]{stacks} bounds the genus of its smooth model by three.

The Hasse--Weil bound \cite[Theorem~3.12]{stoll54} gives at least $p+1-6\sqrt p>20$ rational points. At most $4,2,6,4,4$ points respectively lie at infinity, over $c=0$, over $\Delta=0$ (counting multiplicities downstairs), or on $d=y-z$, $U_2=U_4$. At a remaining point the two roots $X_\pm=(W\pm q)/2$ are distinct and nonzero. For the corresponding $k_\pm$ the difference of the two tests $a_0+ck_\pm^2$, $a_0=U_0+U_3$, is $cq(U_4-U_2)/j^2\ne0$. This proves the second-center test, and in particular $f$ attains every direction in $\Omega$.

\paragraph{The first center.}
Excluding the zeros of the defining product of degree at most nine in $(a,b)$ leaves at least $p^2-9p$ pairs. Each conic has at least $p-1$ affine points. Seek $A$ in the permuted open $\Omega[\pi]$ with $B(A,P)B(P,A)\ne0$ and $T_A P\in\Omega$. A nonidentically zero degree-$r$ form on the cubic cuts out at most $3rp^3/(p-1)$ projective points by the affine cone degree bound. Indeed an affine variety of dimension $d$ and degree $D$ has at most $Dp^d$ points, by slicing each geometric component by a nonconstant coordinate and induction. The two polar conditions cost degree three. On $B(P,A)\ne0$ the map $[A]\mapsto[T_A P]=[T_P A]$ is injective by $T_P^2$, and the complement of $\Omega$ costs degree ten. The inequality $(p^2-9p)(p-1)>39p^3/(p-1)$ leaves an admissible center. All required tests at $p\ge73$ are open unit conditions and the quadratic root is simple. Lift the parameters and then the root. The Chinese remainder theorem on the nine input coordinates now gives \eqref{seedprod}.

\section{One and two entries, and auxiliary three-entry formulas}\label{prodsmall}
\paragraph{One.}
Use $a,r,q$ from Section~\ref{prodcommon} and one further free input $t$. Return $(at,r,qt^3)$. For $X\ne0$ use $d=|X|$, $A=M$ in the content split. Here $M/r=\pm1$. Multiply $b$ by this sign and take $t=X/a$ with the resulting signed $a$. For $X=0$ use $(b,c,D,t)=(M,1,1,0)$ when $M\ne0$ and $(1,N,0,1)$ otherwise.

\paragraph{Two.}
Use $Q(x,y)=x^2-xy+y^2$, $E=(r',s')$, $d=Q(E)$, $\epsilon=1$ or 3, $v=\epsilon v_0$, $K=tE+dW$. Take
\[
 m=\epsilon dv,\qquad Z=d(l,-l)+vK,\qquad
 J=(K_1+K_2)\left[\frac{3}{\epsilon}(dl^2+vl(K_1-K_2))+\epsilon v_0^2 R\right],
\]
where $R=t^2+t(Q(E+W)-Q(E)-Q(W))+dQ(W)$. Since $Q(K)=dR$, multiplication gives $C_2(Z)=mJ$. This uses seven inputs beyond the content parameters.

Given $(Z,m)$ from Section~\ref{prodcommon}, take $\epsilon=3$ if $9\mid m$ and 1 otherwise. Set $h=m/\epsilon$, $v=\operatorname{sgn}(h)\gcd(h,Z_1+Z_2)$, $d=h/v$. At a prime dividing $m$ the sum and $Q$ cannot both vanish except at 3. There, when $3\mid m$, the sum is divisible by 3 and $Q=(Z_1+Z_2)^2-3Z_1Z_2$ has order exactly one. Consequently $\epsilon\mid v$, $\gcd(v,d)=1$, $d\mid Q(Z)$, $3\nmid d$.

Choose $E$ of norm $d$ parallel to $Z$ modulo $d$. For $d=1$ take $(1,0)$. Otherwise $Z_2$ is invertible modulo $d$. The lattice $x\equiv Z_1Z_2^{-1}y\bmod d$ has determinant $d$ and all norms divisible by $d$. Reduce its basis $E,F$ by subtracting nearest multiples and swapping until $Q(E)\le Q(F)$ and the absolute polar product is at most $Q(E)$. Each nontrivial reduction strictly decreases the sum of the norms. Interchange the vectors only to put the shorter one first. The discriminant identity gives $3d^2\ge3Q(E)^2$, so $Q(E)=d$. If a prime of $d$ divided $E_2$, it would also divide $E_1$. But $E$ and $(-E_2,E_1-E_2)$ belong to the lattice and have determinant $d$, so they span it. This contradicts the presence of a vector with second coordinate 1. Solve $dl\equiv Z_1\bmod v$, $vt E_2\equiv Z_2\bmod d$. The residual vector is divisible by $dv$, yielding $W$. At $Z=0$ use $E=(1,0),v_0=m$, $\epsilon=1$ and all other pair inputs zero.

\paragraph{Three entries with an unrestricted index.}
Fix a nonzero signed modulus $m$ and a centered primitive residue $R$ with $m\mid C_3(R)$. With $t,w$ free put
\[
 Z=tR+mw,\qquad J=t^3[C_3(R)/m]+3t^2B(R,w)+3tm B(w,R)+m^2 C_3(w).
\]
For each prime power of $|m|$ take $t$ congruent to the first unit coordinate of $Z$, combine, and center $R=t^{-1}Z\bmod |m|$. Then recover $w$. At $|m|=1$ take $R=0$. When $Y=0$ use $t=w=0$ with the centered residue of $(1,-1,0)$, and for the all-zero target take $m=1$ and $b=0$. This is an effective cover with seven free integers per chart and an unbounded index.

\subsection{Reducing the residue index in three entries}\label{prodindex}
Each full prime power $p^e$ of $|m|$ dividing at least one $Z_i$ is assigned to one such slot $i$. Let $d_1,d_2,d_3$ be the three products and $d_0$ the remaining factor. Assign the sign of $m$ to $d_1$ if any prime power is assigned, otherwise use Section~\ref{prodsmall} directly. Only $d_0$ will remain a modulus index.

For each $i>0$ take the two-entry formula for the other coordinates with $W=0$, inserting a zero at $i$. It outputs $(U_i,d_i,Q_i)$ with $C(U_i)=d_i Q_i$. For slot zero take $U_0=tR$, $Q_0=t^3[C(R)/d_0]$ as in Section~\ref{prodsmall}. Combine two blocks by
\[
 (A,D,Q),(V,d,J)\ \longmapsto\
 (dA+DV,\ Dd,\ d^2Q+D^2J+3dB(A,V)+3DB(V,A)).
\]
Cube expansion verifies this identity even at zero factors. After all four blocks write the result $(A,m,Q)$. Normally return $Z=A+mw$, $J=Q+3B(A,w)+3mB(w,A)+m^2C(w)$. If a pair uses $\epsilon=3$, then $m=9T$ identically, with $T$ obtained by dropping that fixed 9 from the corresponding factor. Put $h=3T$ and return
\[
 Z=A+hw,\qquad J=Q+B(A,w)+hB(w,A)+3T^2 C(w).
\]

\paragraph{Recovery.}
In each block use the target scaled by $(m/d_i)^{-1}\bmod |d_i|$. The pair inverse without $W$ achieves those coordinates modulo $|d_i|/\epsilon_i$. The inserted zero is valid even modulo $|d_i|$. At most one block requires $\epsilon_i=3$. The indexed block achieves the required residues modulo $|d_0|$. Pairwise coprimality gives exactly the precision needed for the final correction $w$. This uses $3+3\cdot5+1+3=22$ free integers. The subcase $d_0=1$ has a fixed finite list of indices. For example $4^3+21^3+5^3=30\cdot315$ assigns $2,3,5$ to distinct positions. If no slot can absorb a prime power, it stays in $d_0$. No uniform bound on the index is used in this auxiliary procedure. Section~\ref{tripleprod} replaces it for the full theorem.

\clearpage
\section{Three cubes with two ordered factors}\label{tripleprod}

We first give a construction with an arbitrary row of $24$ parameters in each block. Section~\ref{compact54} will replace the row by one parameter, reduce the other inputs and combine the rotation choices.
\begin{thm}\label{threeprodthm} The union of the images of the three integer polynomial maps
$\Z^{165}\to\Z^5$ specified in Sections~\ref{tripleassembly} and~\ref{triplemap} is exactly
\[
 \{(x_1,x_2,x_3,M,N)\in\Z^5:x_1^3+x_2^3+x_3^3=MN\}.
\]
The coordinates and the factors retain their order, including zero and negative values. Inputs to each forward map run independently through all integers.
\end{thm}

Use $C(U)=\sum_i U_i^3$, $B(U,V)=\sum_i U_i^2V_i$ and $\rho$ for left cyclic rotation. Write $[U,d,J]$ when $C(U)=dJ$. The operation
\[
 [U,d,J]*[V,h,K]=
 [hU+dV,dh,h^2J+d^2K+3hB(U,V)+3dB(V,U)]
\]
follows by expansion. For $d>1$ call $W=(x,y,z)$ admissible at $d$ if
\[
 \gcd(x,y,z,d)=1,\qquad d\gcd(3,d)\mid C(W).
\]
Call it regular if in addition $(x+y)(x-y)$ is a unit at every $p\mid d$, $p\ne3$, and $3\mid z$ whenever $3\mid d$.

\begin{lem}\label{blockprod} A fixed map with 79 free integers returns $[U,d',J]$. For every regular admissible $W$ at $d$ there are inputs with $|d'|=d$ and $U\equiv W\bmod d$. Any unit multiple of $W$ can then be obtained by scaling the last row of inputs, keeping $d'$ fixed. The map also returns $[0,1,0]$.
\end{lem}

Section~\ref{tripleassembly} deduces Theorem~\ref{threeprodthm} from Lemma~\ref{blockprod}. Section~\ref{triplemap} gives the block, and Sections~\ref{tripleprime}--\ref{tripleend} prove recovery. We adapt the six-cube construction of \cite[\S\S33 and~36]{zeros} to $Y^2+Y=X^3-7$, using a flex as the prescribed reduction. For prime generation on the different curve $y^2=x^3-x$ see \cite[\href{https://hexagonmath.org/pdf/2610.00569v3\#page=63}{\S23.4}]{gre}.

\subsection{Assembly and recovery}\label{tripleassembly}
Fix the label $i\in\{0,1,2\}$. Combine the two blocks, rotating the vector of the second by $\rho^2$ before applying $*$. Write the resulting triple as $[U,D,J]$. The last seven inputs in order are $b,c,l,w_1,w_2,w_3,j$. Set
\[
 a=bcl,\quad r=bc^2l^3,\quad s=b^2c,\qquad a^3=rs,
\]
\[
 U'=U+Dw,\quad J'=J+3B(U,w)+3DB(w,U)+D^2C(w).
\]
Return
\[
 \begin{split}
 Y&=\rho^{-i}(aU'),\quad A=rD,\quad N=sJ',\quad v=(j,j(j-1),j(j-1)),\\
 X&=Y+Nv,\qquad M=A+\sum_k v_k(X_k^2+X_kY_k+Y_k^2).
 \end{split}
\]
Then $C(Y)=AN$ and $C(X)=MN$. There are $2\cdot79+7=165$ inputs.

\paragraph{Undo the last shift.}
Given a target, take $j=2$ if $M=N=0$. Otherwise take $j=1$ if $M=0$ or if $3\mid M$ and $3\nmid N$, and $j=0$ in all other cases. Subtract to obtain $Y,A$. When $M=0$ the subtracted sum is positive except at the all-zero target, by positive definiteness. For $j=1$ and $3\nmid N$ we have $A\equiv-N^2\bmod3$. Thus $3\mid A$ implies $3\mid N$. If $Y=0$ then $N=0$ by these choices. Use both inactive blocks, $b=A,c=l=1,w=0$. Otherwise $A\ne0$.

\paragraph{Extract content.}
Put $g=\gcd_kY_k$, $r=\gcd(A,g^3)$, $u=\gcd(r,g)$, $v_0=\gcd(r/u,g)$, $l=r/(uv_0)$. Valuations give $l\mid v_0\mid u$. Initially take $b=u/v_0$, $c=v_0/l$, so $a=u$. Write $Z=Y/u$, $m=A/r$. At $p\mid m$ we have extracted exactly $3\ord_p(g)$ from $A$, so $Z$ is primitive there and $p\nmid s$. Now $sC(Z)=mN$, giving admissibility at $|m|$ if $|m|>1$.

\paragraph{Split and join.}
If $3\mid m$, cubes modulo 9 show that precisely one coordinate is divisible by 3. Rotate to put it last in $W=\rho^i Z$. Otherwise any $i$ works. At each prime $p\mid m$ other than $3$ at most one cyclic pair fails the unit test. Indeed two failures would force all three entries equal up to signs, impossible for a primitive zero of $C$ modulo $p\ne3$. Write $|m|=he$ assigning the entire 3-part and every passing prime power to $h$ and all others to $e$. Thus $W,\rho W$ work at $h,e$ respectively.

Take signed block factors $d_1=\pm h,d_2=\pm e$ using inactive blocks at modulus 1. Set $f=m/(d_1d_2)=\pm1$. Scale to $fW/d_2\bmod h$ and $f\rho W/d_1\bmod e$. Hence $U\equiv fW\bmod |m|$. Take $w=(fW-U)/D$ and replace $b$ by $fb$. Indeed $f^2=1$, and the new $a,r$ are $fu,fr$. This restores $Y,A$ exactly. Since $A\ne0$, $N$ is forced, completing recovery.

\paragraph{Example.}
At $(1,1,3,29,1)$ take $i=0$, $h=1$, $e=29$. The first pair fails because $1-1=0$. The second block therefore has to hit $(1,3,1)$ modulo 29. In the supplied certificate it gives factor 29 and vector
\[
 (99866005279724439168,-68757144950285116755,82956960878504842107).
\]
Rotate this vector back by $\rho^2$ to get $U$. With $b=c=l=1,j=0$, taking $w=((1,1,3)-U)/29$ recovers the target. This illustrates the gap between the size of a target and that of its parameters.

\section{A marked point and a division-free map}\label{triplemap}
\subsection{The algebra and its multiplication matrix}\label{triplealg}
Use projective coordinates $X,Y,Z$ and the following forms
\[
 \begin{split}
 F&=Y^2 Z+YZ^2+7Z^3-X^3,\quad L=(5Z+Y,4Z-Y,-3X),\\
 H(x,y,z)&=(-3z,4x-5y,x+y).
 \end{split}
\]
Directly $LH=HL=9I$, $C(L)=27F$ and $F(H)=27C$. Write $E$ for the elliptic curve $F=0$ with origin $[0:1:0]$. Its discriminant is $-3^9$. For the group law, torsion and good reduction we use \cite[III.2, III.6 and VII.3--4]{ec48}.

\paragraph{Inputs 1--13.}
Take three groups $(r,s,v,l)$ and then $\eta$. In group $i=0,1,2$ put $D=r^2-rs+s^2$ and use the triple
\[
 [\rho^i(Dl+vr,-Dl+vs,0),Dv,(r+s)(3Dl^2+3vl(r-s)+v^2)].
\]
The identity follows by factoring the sum of two cubes. Combine the groups in order using $*$, starting at $[0,1,0]$, to get $[P,q,Q]$. Mark
\[
 (\chi X,\chi Y,\chi Z)=\eta H(P),\qquad F(\chi X,\chi Y,\chi Z)=qK,\quad K=27\eta^3 Q.
\]
Section~\ref{tripleflex} explains how to prescribe this mark at a flex modulo an auxiliary prime.

\paragraph{Inputs 14--31.}
Use $t_0,k$ to define
\[
 c=t_0-t_0^2+qk,\qquad S=\Z[t]/(t^2-t+c),\qquad \chi t=t_0.
\]
On expressions before reduction, $\chi$ denotes literal substitution. Next use two groups of eight inputs. In group $j=1,2$ the first six are the coefficients of $\ell_j$ in the order $X,tX,Y,tY,Z,tZ$. Use the last two $d_j,e_j$ and $V_1=Y,V_2=Z$ to set
\[
 F_j=V_j^2+\ell_j-\chi(V_j^2+\ell_j)+qd_j+(t-t_0)e_j,\qquad
 \mathcal R=S[X,Y,Z]/(-F,F_1,F_2).
\]
The algebra is free over $S$ with standard monomials $X^aY^bZ^v$ for $a<3$, $b,v<2$. Indeed weights $3,2,2$ give pairwise coprime monic leading powers. Reductions terminate and commute at disjoint leading powers, proving uniqueness also over a coefficient ring. Use the $\Z$-basis
\[
 E_i=t^jX^aY^bZ^v,\quad i=j+2a+6b+12v,\quad 0\le j<2.
\]
In this basis write $\chi$ for the row of literal values. Its reduction modulo $q$ is a ring map by the four defining relations.

\paragraph{Inputs 32--55.}
With integers $b_0,\ldots,b_{23}$ put
\[
 \beta=qb_0+\sum_{i=1}^{23}b_i(E_i-\chi E_i),\qquad M=M_\beta,
\]
where $M_f$ denotes multiplication by $f$ on columns. The mark makes the row $\chi M$ coefficientwise divisible by $q$. Section~\ref{tripleout} gives the quotient explicitly.

\subsection{The block output}\label{tripleout}
For a monomial $m$ define $\delta(m)$ by the following recursion. Set it to zero on the basis. For a reduction $m=m' A$, $A\mapsto\sum a_jm_j$, put
\[
 \delta(m)=\chi(m')\epsilon_A+\sum a_j\delta(m'm_j).
\]
Here $a_j$ are integer scalars after expanding the replacement. In order $A=t^2,X^3,Y^2,Z^2$ take $\epsilon_A=-k,K,-d_1,-d_2$. These values give exactly the difference of replacement and literal values multiplied out as
$\sum a_j\chi(m_j)-\chi(A)=q\epsilon_A$. Consequently $\chi(\operatorname{red}m)-\chi(m)=q\delta(m)$. This is a bounded polynomial computation since only products of basis terms are needed.

Replace row zero of $M$ by the row with entries
\[
 b_0\chi E_j+\sum_{i=1}^{23}b_i\delta(E_iE_j).
\]
Let $d'$ be the determinant of the resulting matrix. Multiplying the new row by $q$ yields $\chi M$, and $\chi E_0=1$. Thus $\det M=qd'$ as a polynomial identity. This uses one evaluation row over $\Z$. For the determinant division compare \cite[\href{https://hexagonmath.org/pdf/2610.00569v3\#page=49}{proof of Lemma~17.1}]{gre} and \cite[\S36.4]{zeros}. The recursion gives the quotient explicitly.

\paragraph{Inputs 56--79.}
With a free row $w$ of length 24 put $\lambda(f)=w\operatorname{adj}(M)f$. For columns $f,g$ write
\[
 J(f,g)=\det\begin{pmatrix}M&g&1\\w&0&0\\wM_f&0&0\end{pmatrix}.
\]
Here $1$ as a column denotes $E_0$. Taking the Schur complement gives
\[
 \lambda(f)\lambda(g)-\lambda(1)\lambda(fg)=\det(M)J(f,g),
\]
since multiplication commutes. Replacing $M$ temporarily by $M+TI$ proves the identity at singular matrices as well. Set
\[
 U_i=\lambda(L_i),\qquad
 J_* = q\sum_{i=1}^3\big(U_iJ(L_i,L_i)+\lambda(1)J(L_i^2,L_i)\big).
\]
The identity twice gives $C(U)=d'J_*$ because $\sum L_i^3=0$ in $\mathcal R$. Return $[U,d',J_*]$. To get $[0,1,0]$, use $(1,0,1,0)$ in all three groups of Section~\ref{triplealg}, $b_0=1$, and zeros elsewhere. Then $q=1,M=I$.

\paragraph{Equivalent evaluation.}
The implementation computes the characteristic polynomial $\Delta(T)=\det(TI-M)$ by the division-free recursion of \cite{berk}. For $R_f=\sum_{j\ge0}w M^j f\,T^{-1-j}$, $\lambda(f)$ is minus the constant coefficient of $\Delta R_f$ and $J(f,g)$ is the constant coefficient of
$\Delta(R_fR_g-R_1R_{fg})$. These follow by the same bordering identity at $TI-M$, since the size 24 is even. Powers through 23 suffice. Thus even $q=0$ requires no exception.

\section{A quadratic point and the correcting prime}\label{tripleprime}
\subsection{Prescribing a flex and local data}\label{tripleflex}
\paragraph{Flex input.}
At a prime $q>3$ where all cube roots of unity are rational, the nine points of $C=0$ with a zero entry are precisely its flexes. Indeed the tangent there has contact three by substitution, and with a flex as origin such points are exactly the kernel of multiplication by three, of size nine. The isomorphism $L$ takes the origin of $E$ to such a point.

For a representative $P_*$ of a flex on $E$ write $L(P_*)$ after rotation as $(x,y,0)$. Activate the corresponding group in Section~\ref{triplealg}, leaving the other two at $(1,0,1,0)$. If $x+y=0$ in $\F_q$ choose $r=1,s=0,v=q,l=x$. Otherwise $x^2-xy+y^2=0$ in $\F_q$. Choose $r,s$ of norm $q$ parallel to $(x,y)$ modulo $q$, and $v=1,l=0$. In both cases the product modulus equals $q$. Choose $\eta$ to correct the unit scale and the factor 9. Thus the mark equals the prescribed representative modulo $q$.

Here is the norm argument, also valid at a composite norm modulus $D$ prime to 3 when $y$ is a unit and the norm vanishes modulo $D$. The lattice $r\equiv xy^{-1}s\bmod D$ has determinant $D$. Reduce a basis by nearest multiples in the norm $Q(r,s)=r^2-rs+s^2$ until the shorter norm $a$ bounds the absolute polar product $b$ with the longer vector of norm $c$. Strict norm decreases suffice. Then $3D^2=4ac-b^2\ge3a^2$, and $D\mid a$ gives $a=D$. The vector $(r,s)$ and $(-s,r-s)$ lie in the lattice and form a basis by their determinant. Hence $s$ is a unit modulo $D$.

\paragraph{Local lifts.}
Fix a regular admissible $W=(x,y,z)$ at $d>1$. Work at each $p^e\parallel d$. Lift $W$ to an exact primitive zero of $C$ over $\Z_p$, retaining its residue. At $p\ne3$ use a unit coordinate. At 3, $x,y$ are opposite units. Changing $x$ by $3^i u$ for $i\ge1$ changes $C$ by $3^{i+1}x^2u\bmod 3^{i+2}$, so the extra factor of 3 suffices. Keep $z$ fixed unless $3^e\mid z$ at 3, when we first put $z=3^{e+1}$. This preserves the required divisibility.

Use the lifted entries in the affine coordinates
\[
 X=-3z/(x+y),\quad Y=(4x-5y)/(x+y),\quad 2Y+1=9(x-y)/(x+y).
\]
Away from 3 they are integral with $2Y+1$ a unit. At 2, $X$ is odd. At 3 write $\ord_3 z=k+1$. Since $Q(x,y)$ has valuation one, $\ord_3(x+y)=3k+2$. Hence $X=3Q(x,y)/z^2$ and
\[
 \ord_3 X=-2k,\quad 3^{2k}X\equiv1\bmod3,\quad
 \ord_3(2Y+1)=-3k.
\]
The representative $3^{3k}(X,Y,1)$ maps by $L$ to $W$ up to a local unit, since $3^{3k}9/(x+y)$ is a unit.

\subsection{Approximating by a quadratic point}\label{triplenbh}
We now construct arithmetic witnesses for the inverse. Put $b_0=3^k$ if $3\mid d$, and $b_0=1$ otherwise. For any missing prime among 2 and 3 prescribe an affine point with $X=1$. Such points exist since $-23$ is a square locally there. At each $p\mid 6d$ choose a sufficiently small open neighborhood of the chosen point, on which $b_0^2 X$ is integral, $b_0^3(2Y+1)$ a unit, and $L(b_0^3 X,b_0^3Y,b_0^3)$ retains the required residues up to units. At 2 and 3 keep $b_0^2X$ a unit. We may impose any further fixed precision in $X$.

In the rest of this prime construction $n$ denotes an auxiliary modulus. Take an even integer $n$ such that every $[u]$ with $u\equiv1\bmod n$ preserves these neighborhoods after shrinking them to cosets. Indeed $E(\mathbb Q_p)$ is compact with arbitrarily small open subgroups. For example the stabilizer under translation of a clopen neighborhood of the identity is open by compactness and lies inside it. Take exponents of the finite quotients.

Choose a large positive integer $a_0$ such that
\[
 D=4a_0^3-27b_0^6,\qquad
 P=\left(a_0/b_0^2,\ (-1+\sqrt D/b_0^3)/2\right)
\]
give a point in all prescribed neighborhoods with suitable local signs. This uses continuity of a local square root at a nonzero square. In particular $D$ is a unit square locally at $6d$, and $D\equiv1\bmod8$. Require it to be a unit square also at the remaining primes $\ell\mid n$. For $\ell\ge11$ the Hasse bound \cite[V.1]{ec48} gives more than four points, so some affine point has $2Y+1\ne0$. At 5 and 7 the counts including the origin are 6 and 9 by direct enumeration. Lift the resulting residue of $a_0$.

Finally impose valuation one on $D$ at a fresh prime outside $6nd$. Such a prime divisor of a value of $4A^3-27b_0^6$ exists by Schur's theorem \cite{schur,lin}. The root is simple, so prescribe a lift modulo the prime squared. All requirements combine by the Chinese remainder theorem.

Thus $K=\mathbb Q(\sqrt D)$ is real quadratic and split at $6nd$. Set $\theta=(1+\sqrt D)/2$ and $S=\Z[\theta]$ so $D\mathcal O_K\subseteq S$. Let $I$ be the product, for $p^e\parallel d$, of the chosen primes above $p$ to powers $e$, using the embeddings chosen for $P$.

We require a prime $\mathfrak q$ of absolute degree one above a rational $q\nmid6ndD$ such that
\[
 I\mathfrak q=(\alpha),\quad \alpha\equiv1\bmod D\mathcal O_K,\quad
 q\equiv1\bmod3,\quad \#E(\F_q)=9H_0,\quad \gcd(H_0,3n)=1.
\]
Section~\ref{tripleray} supplies these simultaneous conditions. These requirements have different roles. The ideal relation builds an element of prescribed absolute norm $dq$. The point count permits the removal of the unwanted factor $q$ through the mark. This is the only use of prime distribution in the proof.

\subsection{Simultaneous conditions on the prime}\label{tripleray}
We adapt the prime choice of \cite[\S36.3]{zeros} to prescribe a ray class and obtain a specific point count. We prove both conditions below. Use the ordinary ray class field $H_K$ of $K$ of modulus $D\mathcal O_K$ and the ray class field $R$ of $\mathbb Q(\omega)$, $\omega^2+\omega+1=0$, of modulus
\[
 9\prod_{\ell\mid n,\,\ell\ne3}\ell .
\]
The latter is Galois over $\mathbb Q$ by invariance of the modulus, unramified away from $3n$. Prescribe in $R/\mathbb Q(\omega)$ the arithmetic Artin symbol of $(\pi_0)$ with
\[
 \begin{aligned}
 \pi_0&\equiv1+3\omega\pmod9,\\
 \pi_0&\equiv1+3\omega\pmod\ell &&(\ell\mid n,\ \ell\ne3,7),\\
 \pi_0&\equiv2\pmod7 &&(7\mid n).
 \end{aligned}
\]
Indeed $N(1+3\omega)=7$, $N(3\omega)=9$. These choices ensure invertibility and $\gcd(N(\pi_0-1)/9,3n)=1$.

The fresh ramified prime gives $K\cap R=\mathbb Q$. Moreover $H_K\cap KR=K$. In fact the intersection is $KR'$ for some subfield $R'$ of $R$. At every possible ramified prime of $R'/\mathbb Q$, the field $K$ splits and $H_K/K$ is unramified, so $R'/\mathbb Q$ is unramified there too. The consequence of Minkowski's discriminant bound in \cite[Theorem~4.9]{ant} gives $R'=\mathbb Q$.

Apply Chebotarev over $K$ in $H_KR$, prescribing the inverse ray class of $I$ and the indicated symbol up to conjugacy on $R$. Absolute degree-one primes suffice since the others have density zero. Exclude the finitely many bad primes. Ray reciprocity gives $I\mathfrak q=(\alpha)$ with the asserted congruence. In particular $\alpha\in S$, $|N\alpha|=dq$. The rational prime $q$ splits in $\mathbb Q(\omega)$ and has a generator $\pi$ congruent to $\pi_0$ or its conjugate modulo the stated modulus. For reciprocity and existence see \cite[V.5.3 and V.5.5]{milne54}, and for density see \cite[Theorem~26.9]{cft48}.

\paragraph{Point count.}
Take a nontrivial cubic character $\psi$ of $\F_q$, extended by zero, and $J=\sum_a\psi(a)\psi(1-a)$. Then $J\overline J=q$. Indeed for the additive character $e(x)=\exp(2\pi ix/q)$ the Gauss sum $G(\chi)=\sum_x\chi(x)e(x)$ has squared modulus $q$ for nontrivial $\chi$, by writing $x=ty$ in the double sum and summing over $y\ne0$. Grouping by $x+y$ yields $G(\psi)^2=JG(\psi^2)$.

Modulo $(1-\omega)^2$ one has $J\equiv-1$. Expand $\omega^r$ to first order. The sum of the exponents is zero modulo 3 because $\prod_{a\ne0,1}a(1-a)=1$. The constant is $q-2$. The six units are distinct modulo 3, so $-J=\pi$ or $\bar\pi$. Counting $x^3+y^3=1$ by multiplying the two counts $1+\psi+\bar\psi$ gives $q+J+\bar J-2$ (each mixed sum is $-1$ by $a/(1-a)$). Add three points at infinity. Thus $\#E(\F_q)=N(1+J)=N(1-\pi)$ as required.

\subsection{Returning to the integer inputs}\label{tripleback}
To move the reduction into the subgroup of flexes, choose $u\equiv1\bmod n$ divisible by $H_0$, possible by coprimality. Then $P'=[u]P$ retains the local conditions of Section~\ref{triplenbh} and reduces to a flex at $\mathfrak q$, since the 3-primary subgroup has order 9 and contains the nine flexes. It is affine over $K$ by the neighborhood at 2. Conjugation sends $P'$ to $-P'$, so $X'$ and $(2Y'+1)/\sqrt D$ are rational.

\paragraph{Denominators.}
At primes outside $D$, any negative valuation of $X'$ is even by $4X'^3-27=D((2Y'+1)/\sqrt D)^2$. At $\ell\mid D$ the curve has good reduction and $P$ reduces to a nonzero point of order two. Since $u$ is odd, $P'$ has that same reduction. Moreover $2Y'+1$ is divisible locally by $\sqrt D$ even for nonsquarefree $D$. Indeed on the affine model the involution is $Y\mapsto-1-Y$. Its fixed subscheme on this affine chart has equation $2Y+1=0$. Multiplication by $u$ commutes with it, hence pulls that ideal into itself near the reduction of $P$ where both points are affine. Evaluate at $P$ and use $2Y+1=\sqrt D/b_0^3$.

At 2 the point is integral by the prescribed neighborhood. Thus $X'=a/b^2$ in lowest terms, $b>0$ odd, and $T=b^3(2Y'+1)/\sqrt D$ is integral at every prime by the equation and the preceding divisibility. We have
\[
 4a^3-27b^6=T^2D,\qquad
 P_*=(ab,T\theta-(T+b^3)/2,b^3).
\]
Here $3\nmid a$, and $T$ is odd and coprime to $d$ by the local choices. In detail $b/b_0$ is a unit at $6d$ by the prescribed valuations, and $T$ is a unit there because both $b_0^3(2Y'+1)$ and $\sqrt D$ are units there. Conjugate the choice of generator $\theta$ if needed to use $T>0$. The triple $P_*=(x_*,y_*,z_*)$ represents $P'$ and is primitive over $S$ since at primes of $b$ the relation makes $T\sqrt D$ a unit. Write $\alpha=A+L_0\theta$, changing its sign to get $L_0>0$. Then $\gcd(L_0,dq)=1$ since over each prime dividing $dq$ exactly one prime occurs in $(\alpha)$.

\paragraph{Realize the algebra.}
Use Section~\ref{tripleflex} to mark $P_*\bmod\mathfrak q$, let $t_0$ lift $\theta\bmod\mathfrak q$ and set $k=((1-D)/4-t_0+t_0^2)/q$. Thus $t$ identifies with $\theta$. Write $(G,H_1,I_1)$ for the gradient of $-F$ at $P_*$. Here $G=3(ab)^2$, $H_1=-T\sqrt D\,b^3$, $I_1=-y_*^2-2y_*z_*-21z_*^2$.

Take $\tau$ equal to $3a$ with all prime factors of $b$ stripped off. Then $W_0=H_1+\tau I_1$ has norm coprime to $G$. At primes dividing $b$, $I_1$ is a unit and $H_1$ vanishes modulo the prime. At the other primes of $3a$, $H_1$ is a unit by the displayed equation and the local choice at 3. Choose an integer $v$ inverse to $G$ modulo $|N(W_0)|$ and put $w=(1-vG)/N(W_0)$. The rows $(-w\overline W_0,v,0)$ and $(0,-\tau,1)$ below the gradient give determinant one by expansion. This choice is made only during recovery.

\section{Splitting the algebra, recovery and checks}\label{tripleend}
Choose $\ell_j$ so that the gradients of $F_j$ at $P_*$ are these two rows. Choose the constants so $F_j(P_*)=0$. Indeed the needed adjustment vanishes at the mark modulo $q$, and the kernel in $S$ consists of $\Z q+\Z(\theta-t_0)$.

For the construction of the idempotent by divided differences, compare \cite[\href{https://hexagonmath.org/pdf/2610.00569v3\#page=38}{proof of Lemma~12.1, p.~38}]{gre}. The gradient completion in Section~\ref{tripleback} lets us use a single determinant. Write the column $(-F,F_1,F_2)^t$ as a matrix times $(X-x_*,Y-y_*,Z-z_*)^t$ by telescoping one variable at a time. The determinant $e$ of this matrix in $\mathcal R$ specializes to 1 at $P_*$ and kills each difference by the adjugate identity. Thus $ef=f(P_*)e$ and $e^2=e$. In particular $e\mathcal R\simeq S$. As in \cite[Lemma~76]{zeros}, take $\beta=1+(\alpha-1)e$, corresponding to $(\alpha,1)$. It is zero at the mark modulo $q$, hence has exactly the form in Section~\ref{triplealg}. Multiplication acts by $\alpha$ on the first summand and by 1 on the complement. Thus $\det M=N(\alpha)=\pm dq$.

For the branches at $d$ let $E_*$ denote evaluation at $P_*$ followed by the chosen reductions of $S$ modulo $d$. Then
\[
 E_* M=\alpha_* E_*,\qquad E_*\operatorname{adj}(M)=(\overline\alpha)_* E_*.
\]
For the latter identity use the characteristic polynomial $(T-1)^{22}(T-\alpha)(T-\bar\alpha)$, or first take the evaluation row over $S$ before reducing. The scalar $(\bar\alpha)_*$ is a unit because the opposite primes do not divide $(\alpha)$. Since $L(P_*)$ gives the required projective residues, a multiple of $E_*$ for the final row gives $U\equiv W\bmod d$, with any further unit rescaling allowed. This proves Lemma~\ref{blockprod} and hence Theorem~\ref{threeprodthm}.

\paragraph{Effective search.}
A slow universal inverse simply enumerates integer inputs by increasing height. The supplied program searches for witnesses instead. Write $d=3^e h$ with $3\nmid h$. Here $Q(x,y)=x^2-xy+y^2$ as in Section~\ref{tripleflex}. Enumerate $b=3^k s$ with $s>0$ coprime to $6h$, and $a\equiv X b^2\bmod h$ using Section~\ref{tripleflex}. If $e>0$ and $3^e\nmid z$ use
\[
 a\equiv (Q(x,y)/3)s^2/(z/3^{k+1})^2\pmod{3^{e-k}}.
\]
Indeed the lift changes $Q$ by a multiple of $3^{e+1}$ since $2x-y\equiv0\bmod3$. When $3^e\mid z$ use $k=e$ and $a\equiv s^2\bmod3$. The neighborhoods of Section~\ref{triplenbh} can enforce these precisions in $X$. If $e=0$ take $k=0$.

Enumerate odd $T>0$ with $T^2\mid4a^3-27b^6$, testing both branches at 3. Elsewhere the desired $Y$ fixes the branch. Enumerate $L_0>0$ and all $A$ with $A+L_0\theta\equiv0$ on those branches. Set $q=|N(\alpha)|/d$. For the prime witness one has $q\mid 3ab$ or $q\mid27b^6-a^3$ by multiplying the first two coordinates of $L(P_*)$. Increasing all search bounds eventually includes such a witness.

\clearpage
\subsection{Additional witnesses and implementation checks}\label{tripleimpl}
The implementation accepts extra witnesses when they meet the same algebraic tests. It can use $q=1$ with $\eta=0$. For composite $q$ prime to $6dDL_0$, it requires one common zero coordinate modulo $q$ and primitive residues. For the remaining pair $(x,y)$ take $v=\gcd(q,x+y)$ and $D_1=q/v$. These parts are coprime because a primitive pair cannot have both factors of $x^3+y^3$ zero at a prime other than 3. Take $(r,s)$ of norm $D_1$ as in Section~\ref{tripleflex}, using $(1,0)$ if $D_1=1$. Choose a unit scale $h_0$ equal to 1 modulo $v$ with $h_0vs\equiv y\bmod D_1$ and solve $D_1l\equiv x\bmod v$. Set $\eta\equiv h_0/9\bmod q$. The resulting mark is correct on both factors.

For residues $(x,-x,0)$ one can also use the origin $(0,1,0)$ of $E$ directly. Use $q=1$, $S=\Z[t]/(t^2-t)$, $\alpha=1+(d-1)t$, and evaluate at $t=1$. The norm is $d$ and the opposite value is 1. The gradient at the origin is $(0,0,-1)$, completed as in Section~\ref{tripleback} with $\tau=1$. The same splitting works. For every shortcut the inverse replays the forward formula and checks all five outputs.

\begin{center}
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Target triple & $M$ & $N$ & label $i$ & $q_1$ & $q_2$\\
\midrule
$(1,1,3)$ &29&1&0&1&7\\
$(1,14,15)$ &30&204&0&7&7\\
$(1,14,19)$ &49&196&2&13&1\\
$(1,14,19)$ &343&28&2&3547&1\\
\bottomrule
\end{tabular}
\end{center}
Here $q_1,q_2$ are intermediate values computed from the inputs. Only $i$ labels the chart. The \href{https://mandolin.github.io/mandolin-maths-base/multicubes/products/products-v1.1.zip}{three-cube archive} contains 109 ordered test cases and their full input vectors. A second implementation reconstructs the 218 nonsingular witness matrices and replays the outputs with exact arithmetic. A further 150 unrestricted forward tests include singular cases. These are software checks only.

\paragraph{Interpreting an inverse certificate.}
A certificate for Theorem~\ref{threeprodthm} consists of a rotation label $i$ and the $165$ integers. The first $79$ and the next $79$ specify the two blocks, and the last seven perform the assembly. For verification, compute the two block triples, rotate the second vector back by $\rho^2$, and apply the formulas in Section~\ref{tripleassembly}. Compare all five outputs in order. The auxiliary prime, the point on the elliptic curve and the local choices explain why such a certificate exists. They are unnecessary for checking the certificate once given.

\paragraph{Boundary of the conclusion.}
For a target $(X,0,0)$ the inverse solves a prescribed-output problem. Varying its recovered inputs freely still gives solutions of $C_n(X)=MN$ but may change either factor. Equations on the parameters would be needed to keep both factors zero. In particular the five-entry product construction in Section~\ref{prodfive} gives no conclusion about exact zero-sum coverage beyond the local statement proved there.

\clearpage
\section{Three cubes with 43 or 61 inputs}\label{compact54}

\begin{thm}\label{compactthm}
The set $\mathcal Y_3$ is the union of the images of three integer polynomial maps on $\Z^{43}$. It is also the image of a \emph{single} integer polynomial map on $\Z^{61}$. All inputs in both statements are unrestricted. Each construction admits recovery by enumeration.
\end{thm}

We keep the rank-$24$ algebra of Section~\ref{triplemap} and the arithmetic witnesses of Sections~\ref{tripleprime}--\ref{tripleend}. The new step is a polynomial substitution from $18$ integers into the $79$ inputs of Lemma~\ref{blockprod}. Its image contains the witnesses needed for recovery, and the identities of Section~\ref{tripleout} hold on every input, even at singular matrices. Two blocks suffice for each fixed rotation. A third block absorbs the rotation label.

\subsection{A compressed block}\label{block18}
Use the ordered list
\[
 (i,j,r,s,v,\eta,\ h,k,\ X_0,Y_0,Z_0,T,\ \tau,u,v_0,\ a,L,\ \lambda).
\]
Here $i,j$ are free integers within a block. The rotation label of Section~\ref{tripleassembly} will be denoted by $i_*$ below. We use $L$ as a scalar and write $L_i$ for the three linear forms in Section~\ref{triplealg}.

\paragraph{Six inputs for the mark.}
Take $(b_0',b_1',b_2')=(1-i,i(1-j),ij)$. For group $\nu=0,1,2$ of Section~\ref{triplealg} use
\[
 (r_\nu,s_\nu,v_\nu,l_\nu)
   =\big(1+b_\nu'(r-1),\,b_\nu's,\,1+b_\nu'(v-1),\,b_\nu'\big)
\]
and keep $\eta$. This gives the modulus $q$ and the marked coordinates $\chi X,\chi Y,\chi Z$. For recovery the choices $(i,j)=(0,0),(1,0),(1,1)$ activate any one group. The others have modulus one. To mark a flex modulo the auxiliary prime, rotate the desired direction to $(x',y',0)$. If $x'+y'=0$ modulo $q$, take $(r,s,v)=(1,0,q)$, giving direction $(1,-1,0)$. Otherwise take $(r,s)$ of norm $q$ parallel to $(x',y')$ as in Section~\ref{tripleflex}, and take $v=1$. Fixing $l_\nu=1$ in the active group then adds a multiple of $q$ to the first two coordinates. In both cases $\eta$ corrects the unit scale and the factor $9$. This retains every required flex mark.

\paragraph{Six inputs for the quadratic ring and the point.}
Use $t_0=h$ and $k$ as in Section~\ref{triplealg}. In $S=\Z[t]/(t^2-t+c)$, $c=h-h^2+qk$, put
\[
 x=\chi X+qX_0,\qquad
 y=\chi Y+qY_0+(t-h)T,\qquad z=\chi Z+qZ_0 .
\]
Write $P=(x,y,z)$. This includes every point $P_*$ used in Section~\ref{tripleback} with the indicated mark, since its first and third coordinates are integers and the second belongs to $S$. In forward evaluation $P$ need not lie on $F=0$.

\paragraph{Three inputs for the gradients.}
Write $(G,H,I)=\nabla(-F)(P)$, $W=H+\tau I$, and use the involution $\bar t=1-t$. Set
\[
 R_1=(-u\bar W,v_0,0),\qquad R_2=(0,-\tau,1).
\]
For $V_1=Y,V_2=Z$ let $\ell_j$ have coefficient row $R_j-\nabla(V_j^2)(P)$ and let $g_j=V_j^2+\ell_j$. Thus $F_j=g_j-g_j(P)$ has the required gradient and vanishes at $P$. We specify its two constant-term inputs below. In recovery take the rows completing the gradient in Section~\ref{tripleback}. The gradient determinant then equals one. There is no determinant condition on the free inputs.

\paragraph{Two inputs for the multiplier.}
Use the free algebra $\mathcal R$ of Section~\ref{triplealg} with these relations. Put $D_0=-F,D_1=F_1,D_2=F_2$. Let $A$ be the three-by-three telescoping matrix expressing
\[
 (D_j(X,Y,Z)-D_j(P))_{j=0}^2=A\,(X-x,Y-y,Z-z)^t .
\]
For each row take the divided differences obtained by successively replacing $X,Y,Z$ by $x,y,z$, in that order. Each is computed by the difference of powers identity. Put $e=\det A$ in $\mathcal R$. For $f\in\mathcal R$ write $\widetilde f$ for its standard representative in the basis $E_j$. Set
\[
 \delta=\widetilde e(P)\in S,\qquad
 \alpha=qa+L(t-h),\qquad
 \beta=\delta+(\alpha-1)e\in\mathcal R .
\]
The order of these operations matters. Compute $\widetilde e$ \emph{before} substituting $P$. For general inputs substitution at $P$ need not respect $F=0$.

\paragraph{One input for the last row.}
For $A_0+B_0t\in S$ let $[t](A_0+B_0t)=B_0$. Take
\[
 w_j=\lambda [t]\widetilde E_j(P),\qquad 0\le j<24 .
\]
These assignments give $6+6+3+2+1=18$ inputs.

\subsection{The polynomial substitution at every input}\label{errors18}

We must supply the two constants for each $F_j$ and the coefficient $b_0$ of Section~\ref{triplealg} without dividing by $q$. For this purpose track a ring element $A+Bt$ by $(A,B,r)$ with reference integer $z_{\rm ref}=A+Bh-qr$. Use componentwise addition. For a product take
\[
 \begin{aligned}
 A'&=A_1A_2-cB_1B_2,\\
 B'&=A_1B_2+A_2B_1+B_1B_2,\\
 r'&=r_1z_{{\rm ref},2}+(A_1+B_1h)r_2-kB_1B_2 .
 \end{aligned}
\]
Then $A'+B'h-qr'=z_{{\rm ref},1}z_{{\rm ref},2}$ by $h-c-h^2=-qk$. Start $x,y,z$ with errors $X_0,Y_0,Z_0$, respectively. Start $t$ and each already reduced coefficient of $\ell_j$ with error zero. Consequently, if $g_j(P)$ has triple $(A,B,r)$, its reference is $\chi(g_j)$ and
\[
 g_j(P)=\chi(g_j)+qr+(t-h)B .
\]
Use $d_j=-r$ and $e_j=-B$ in Section~\ref{triplealg}. This gives precisely $F_j=g_j-g_j(P)$.

Write $e=\sum_{j=0}^{23}e_j^*E_j$ and evaluate its reduced representative by the same rule, starting the integer coefficients with error zero. Let $r_\delta$ be the resulting error and write $\chi e=\sum e_j^*\chi E_j$. The literal value on the basis representative of $te$ is
\[
 \chi(te)=h\chi e-qk\sum_{l=0}^{11}e_{2l+1}^*\chi E_{2l},
\]
since $E_{2l+1}=tE_{2l}$. Hence the constant input for the multiplier is
\[
 b_0=r_\delta+a\chi e-kL\sum_{l=0}^{11}e_{2l+1}^*\chi E_{2l}.
\]
Indeed $\chi(\delta)=\chi e+qr_\delta$ and $qb_0=\chi(\beta)$. Use the actual coefficients of $\beta$ at $E_1,\ldots,E_{23}$ as $b_1,\ldots,b_{23}$. These choices reconstruct the constant coefficient as well, including when $q=0$. This completes the polynomial substitution. The resulting block $[U,d',J_*]$ satisfies $C(U)=d'J_*$ identically.

\subsection{Preservation of the arithmetic witnesses}\label{wit18}

Use a witness from Sections~\ref{tripleprime}--\ref{tripleend} for a regular admissible target at $d>1$. The preceding choices recover the mark, the quadratic order, $P=P_*$ and the required gradients. Now $F(P_*)=0$. The telescoping determinant is the idempotent in Section~\ref{tripleend} and $\delta=1$. If the correcting element is $\alpha=A_0+L t$, its marked value is zero modulo $q$, so $a=(A_0+Lh)/q$ is an integer in recovery. Thus $\beta=1+(\alpha-1)e$ and the determinant is again $\pm dq$.

For any $f\in\mathcal R$, evaluation at $P_*$ sends $\operatorname{adj}(M_\beta)f$ to $\bar\alpha f(P_*)$. Indeed multiplication acts by $\alpha$ on the rank-two summand and by the identity on its complement. Since the determinant is $N(\alpha)\ne0$, the assertion follows over $\Q$ and then integrally. If $f(P_*)=a_1+b_1t$, the last row gives
\[
 w\operatorname{adj}(M_\beta)f
 =\lambda[t]\big((A_0+L-Lt)(a_1+b_1t)\big)
 =\lambda(A_0b_1-La_1).
\]
On the prescribed branches write $t=r_0\bmod d$. Then $A_0+Lr_0\equiv0\bmod d$, and $L$ is a unit modulo $d$ by Section~\ref{tripleback}. The last expression is congruent to $-\lambda L(a_1+b_1r_0)$ modulo $d$. Applied to the three forms $L_i$, this recovers any desired unit multiple with a single integer $\lambda$ and leaves $d'$ unchanged.

Finally the fixed input
\[
 I_0=(0,0,1,0,1,0,\ 0,0,\ 0,1,0,0,\ 1,1,0,\ 1,0,\ 0)
\]
gives $q=1$, $P=(0,1,0)$, $\alpha=1$, $\delta=1$ and $w=0$. Its output is the neutral triple $[0,1,0]$. We have now proved all assertions of Lemma~\ref{blockprod} for the compressed block.

\subsection{Three rotations and a single map}\label{merge18}

\begin{proof}[Completion of the proof of Theorem~\ref{compactthm}]
Two compressed blocks in Section~\ref{tripleassembly} give $2\cdot18+7=43$ free integers for each fixed $i_*=0,1,2$.

For a single formula take three independent compressed blocks $[U_j,d_j,J_j]$, $j=0,1,2$. Form their product under $*$ in that order after replacing $U_j$ by $\rho^{-j}U_j$. Call the result $[U,D,J]$. Use the last seven inputs and the formulas of Section~\ref{tripleassembly} with the outer rotation fixed to the identity. This gives $3\cdot18+7=61$ free integers. The product identity holds even if all three blocks are active.

To recover any certificate of the $43$-input construction, place its two blocks in positions $i_*$ and $i_*+1$ modulo three, and put $I_0$ in the vacant position. The operation $*$ is commutative, has neutral triple $[0,1,0]$ and commutes with a common permutation of the vectors. The new vector is therefore the old combined vector rotated by $\rho^{-i_*}$, with the same scalar entries. Rotate the correction $w$ by $\rho^{-i_*}$ as well, retaining $b,c,l,j$ in the last seven inputs. The final shear sees exactly the original $Y,A,N$, giving the five ordered outputs. This argument also covers the wrap from position two to position zero. The new formula has no rotation label. Exhaustive search terminates by the coverage just proved.
\end{proof}

\paragraph{A reproducible certificate.}
Take $I_0$ as the first block and
\[
 I_1=(1,1,3,1,1,-2,\ 1,3,\ -2,-6,5,5,\ -24,-37,27632134,\ 2,1,\ 6)
\]
as the second. The second block gives
\[
 [(378,-432,-144),29,-1020600].
\]
With label $i_*=0$ and final inputs $(1,1,1,5,-13,15,0)$, the corrected vector is
\[
 (-144,378,-432)+29(5,-13,15)=(1,1,3).
\]
The factors are $(29,1)$. For the single map take $(I_0,I_1,I_0)$ and the same final inputs. This example can be checked with the displayed polynomial formulas alone.

\clearpage
\section{Recovery without factorization}\label{alternatives}
\subsection{Both factors, including the double zero}\label{bothfactors}

For $n\ge6$ we combine the local construction of Section~\ref{prod6local} with a cubic expansion. The inverse uses a finite search over residue classes. Section~\ref{prodcommon} saves one input by extracting only the content needed at primes dividing the residual modulus.

\begin{thm}\label{both}
For each fixed $n\ge6$, the integral solutions of
\[
             MN=C_n(X)
\]
are covered by finitely many integer polynomial maps with $3n+12$ free integers per map. The factors are ordered. There is a terminating inverse that requires no prime factorization.
\end{thm}

\begin{proof}
Start with $U$ in \eqref{liftJ}, writing $m$ for the fixed divisor $d$ in that formula. Add four unrestricted inputs $b_0,b_1,b_2,b_3$ and put
\[
 a=b_0 b_1 b_2 b_3,\qquad r=b_1 b_2^2 b_3^3,\qquad q=b_0^3 b_1^2 b_2,\qquad rq=a^3.
\]
Add $H$ and $n$ inputs $w_i$. Write $L=B(U,T)$ and $K=B(T,U)$ in the three rows below.
\[
\begin{array}{c|c|c|l}
 \delta &h&T&F\\ \hline
 1&H&w&3L+3hK+h^2 C_n(T)\\
 3&H&(w_1,\ldots,w_{n-1},3w_n-\sum_{i<n}w_i)& L+hK+h^2 C_n(T)/3\\
 3&3H&w& L+hK+3H^2 C_n(T).
\end{array}
\]
In the middle row the quotient is coefficientwise integral. In fact with $s_i=\sum_{j<i}T_j$ it is $9w_n^3-\sum_i s_iT_i(s_i+T_i)$. The outputs before any optional moves are
\begin{equation}\label{prodout}
      X=a(U+hT),\qquad M=r\delta h,\qquad N=qF.
\end{equation}
Indeed $C_n(U+hT)=\delta h F$. Allow an exchange of the factors, and then either no change or one of the $n$ polynomial moves
\begin{equation}\label{shear}
 (X,M,N)\longmapsto
 (X+M e_i,\ M,\ N+3X_i^2+3MX_i+M^2).
\end{equation}
The cube expansion proves the identity for every input.

For the inverse first suppose $M\ne0$ and $X\ne0$. Let $a$ be the positive content of $X$, $Z=X/a$, $r=\gcd(M,a^3)$ and $d=M/r$. Then $d\mid C_n(Z)$ because $\gcd(d,a^3/r)=1$. To realize the four inputs, successively take
\[
 d_1=\gcd(r,a),\quad d_2=\gcd(r/d_1,a),\quad d_3=r/(d_1d_2).
\]
The inclusions $d_3\mid d_2\mid d_1\mid a$ follow by taking valuations, or successive gcd removal. Use $(a/d_1,d_1/d_2,d_2/d_3,d_3)$.

Put $\delta=\gcd(d,3)$ and $h=d/\delta$. Then $|h|\gcd(h,3)\mid C_n(Z)$. By Section~\ref{prod6local} choose $U\equiv Z\bmod |h|$ and put $T=(Z-U)/h$. When $\delta=3$ and $3\nmid h$, reduction of the cube expansion modulo three gives $\sum T_i=0\bmod3$, exactly the middle row. When $3\mid h$ use the last row. This recovers $X,M$ exactly, forcing $N$. For $X=0$ use $a=r=q=1$, the first row, $H=M$, $U=T=0$. Exchange factors if needed.

For $M=N=0$, $X\ne0$, pick any $X_i\ne0$. Recover $(X,0,-3X_i^2)$ by the preceding cases and apply \eqref{shear}. The all-zero target is immediate. This supplies all inverse cases.

For a finite inverse without factoring, try all positive divisors $m$ of $6^{14}$. For each, search the $2n+7$ raw inputs $(t,t',g)$ modulo $m|h|$, testing
\[
 J(t,t')\equiv0\pmod m,\qquad gJ(t,t')\equiv m Z\pmod {m|h|}.
\]
Section~\ref{prod6local} proves success for at least one such $m$, namely the product of the required local content powers. Reducing $(t,t')$ modulo $m$ gives $b$, and subtracting $b$ and dividing by $m$ gives $z$ in \eqref{liftJ}. This tries at most $\sum_{m\mid6^{14}}(m|h|)^{2n+7}$ tuples. A practical alternative splits $|h|$ into prime powers and uses the local tests of \cite[\S17]{zeros}, lifting at 3 as in Section~\ref{prod6local}.
\end{proof}

\paragraph{What happens to the zero section.}
For $(2,7,55,-1,-21,-54)$ with both factors zero one may first use $-12$ as the nonzero factor and then apply \eqref{shear} at position one. The supplementary example uses $m=512$ and $h=-4$. The recovered vector $U$ has cube sum zero and the required residues. Its first coordinate has 59 digits. The correction $hT$ restores the target exactly.

In particular, the projection of the double-zero fiber covers every integral zero, with a computable preimage. The fiber still imposes equations. In the first row of \eqref{prodout} the remaining equation for the other factor to vanish, when $q\ne0$, is
\[
       3B(U,T)+3hB(T,U)+h^2 C_n(T)=0 .
\]
If $C_n(T)=0$ and $B(T,U)\ne0$, substitution gives
$B(T,U)(U+hT)=T_T(U)$.
This specialization returns the secant multiplier. Allowing $T$ with nonzero cube sum leaves a quadratic in $h$. The product theorem alone therefore does not supply an unrestricted cover of the zero section by this substitution.

\subsection{A factorization-free inverse at zero factors}\label{shortzero}
An elementary cubic construction bypasses the local tables when a factor vanishes.
\begin{prop}\label{zeroprop}
For $n\ge2$ a finite family of polynomial maps in $2n+1$ free integers into the product equation attains every target $(X,M,N)$ with $C(X)=MN=0$. For other parameters these maps can produce nonzero products. In particular the proposition does not parametrize the zero-sum equation itself.

\end{prop}
\begin{proof}
Take $a\in\Z$ and $t,w\in\Z^n$. Choose $(s,\epsilon)$ in $\{(3,1),(1,1),(1,-1)\}$. Set $Y=t$ for $s=1$. For $s=3$ keep the first $n-1$ entries and take $Y_n=3t_n-\sum_{i<n}t_i$. Write $F=C(Y)/s$. This is an integer polynomial. Indeed for $s=3$, with $u_i=\sum_{j<i}Y_j$, telescoping gives $F=9t_n^3-\sum_i u_iY_i(u_i+Y_i)$. Output
\[
\boxed{\begin{aligned}
 X&=a(Y+Fw),\qquad M=\epsilon a^3 F,\\
 N&=\epsilon\left(s+3B(Y,w)+3F B(w,Y)+F^2 C(w)\right).
\end{aligned}}
\]
Allow a final exchange of $M,N$. Expansion proves the identity even at $F=0$.

\paragraph{Inverse.}
After exchange let $M=0$ and $N=b$. Take $a$ to be the nonnegative content of $X$. If $a>0$ take $Y=X/a$. Otherwise take $Y=(1,-1,0,\ldots,0)$ and $a=0$. In both cases $C(Y)=0$ and $Y$ is primitive. For $b\equiv0,1,2\pmod3$ respectively take the three choices above in order. The $s=3$ coordinate change is invertible at $Y$ since $Y_i^3\equiv Y_i\bmod 3$. Since $\gcd_i Y_i^2=1$, the extended Euclidean algorithm supplies an integral $w$ with $B(Y,w)=(\epsilon b-s)/3$.
Then $F=0$ and the output is precisely $(X,0,b)$. No factoring or search over a modulus occurs. Putting $a^3$ entirely in the vanishing factor lets $b$ be arbitrary even for nonprimitive $X$.

\end{proof}
\paragraph{Example.}
For $X=(2,7,55,-1,-21,-54)$ and $M=N=0$, use $a=1$, $s=3$, $\epsilon=1$,
\[
 t=(2,7,55,-1,-21,-4),\qquad w=(12,-1,0,0,0,0).
\]
Here $4\cdot12-49=-1$. The formula gives $Y=X$, $F=0$ and $N=3-3=0$.

\paragraph{Limit of this specialization.}
For $a\ne0$ the first factor before exchange vanishes exactly when $C(Y)=0$. Recovering the second factor at each known primitive zero leaves that first equation in the parameters unchanged. For $n=6,7$ the displayed maps therefore give a particularly quick replay, without giving a free zero-sum cover.

The \href{https://mandolin.github.io/mandolin-maths-base/multicubes/product/}{earlier calculator} implements both this inverse and the one from Theorem~\ref{both}. A separate check replays 946 zero-factor targets, including 224 double zeros and 236 targets with at least one coordinate of 1000 or more digits. It also checks 7551 single-parameter changes against the product identity. These checks are independent of the proof above.

\vspace{6pt}
\section{Distributing the cubic content}\label{manytools}

Fix $k\ge3$, put $m=k-1$ and reserve the last position for the final factor. The first $m$ factors need not be relatively prime. For example, replacing a modulus of 36 by $6\cdot6$ and matching two residues modulo 6 would lose information modulo 36. For two and for four or more entries we retain the aggregate modulus in the local calculation. For three entries we will change the moduli reversibly.

\subsection{The scale and the positions}\label{alloc}
For $1\le i\le j\le l\le k$ introduce $T_{ijl}$. We sort the indices when using an unordered triple. Let $\nu_i(\tau)$ count the occurrences of $i$ in the triple $\tau$. Define
\begin{equation}\label{scale}
 a=\prod_\tau T_\tau,\qquad R_i=\prod_{\tau:\,\nu_i(\tau)>0}T_\tau^{\nu_i(\tau)},
 \qquad \prod_{i=1}^k R_i=a^3.
\end{equation}
There are $L=\binom{k+2}{3}$ inputs. Thus $(Z,D_1,\ldots,D_k)\mapsto(aZ,R_1D_1,\ldots,R_kD_k)$ preserves the equation. For instance $T_{112}$ contributes twice to the first position and once to the second.

Suppose $g>0$ and $g^3\mid\prod_i M_i$ with all $M_i\ne0$. For each prime $p\mid g$ select a total of $3\ord_p g$ copies of $p$ from the positions, taking at most $\ord_p M_i$ from position $i$. Group the selected copies into triples. Starting with all inputs equal to 1, multiply the input indexed by each triple of positions by $p$. This gives $a=g$ and $R_i\mid M_i$. If $M_o=0$ one may instead set $T_{ooo}=g$ and all other inputs to 1.

For $X=0$ choose a position $o$ with $M_o=0$. Starting from the solution $Z=e_1$ with all factors 1, set
\begin{equation}\label{originscale}
 T_{ooo}=0,\qquad T_{ooj}=M_j\quad(j\ne o)
\end{equation}
and all remaining inputs to 1. This works even when many other factors vanish.

\paragraph{One cube.}
Return $(a,R_1,\ldots,R_k)$. For $X_1\ne0$ use the allocation with $g=|X_1|$. The absolute values of the $R_i$ exhaust the target factors. Adjust the sign of each $T_{iii}$ to match $M_i$. Now $a^3=X_1^3$ gives $a=X_1$. Equation~\eqref{originscale} treats the other case.

\subsection{A reversible change at one position}\label{moveK}
For a solution $(Z,D_1,\ldots,D_k)$ put $P_i=\prod_{j\ne i}D_j$, computed by omitting the indicated position. For $v\in\Z^n$ define $S_i(v)$ by
\begin{equation}\label{kmove}
 \begin{aligned}
  Z'&=Z+P_i v,\\
  D'_i&=D_i+3B(Z,v)+3P_i B(v,Z)+P_i^2 C(v),\qquad D'_j=D_j\quad(j\ne i).
 \end{aligned}
\end{equation}
Expansion gives $C(Z')-C(Z)=P_i(D'_i-D_i)$. The increment equals
$\sum_l v_l(Z_l^2+Z_l Z'_l+{Z'_l}^2)$, so $S_i(-v)$ is the inverse even for $P_i=0$.

\section{Splitting the two-factor formulas}\label{manysplit}
Assume $n=2$ or $n\ge4$. We describe how to substitute products into the maps of Sections~\ref{prodcommon}--\ref{prodsmall} and read off every factor separately.

\paragraph{The zero positions.}
In the forward direction the final operations are $S_i(j_i\mathbf1)$ in order $m,\ldots,1$ for fixed $j_i\in\{0,1\}$. In recovery start with the target and visit $1,\ldots,m$. Leave each nonzero factor alone. At a zero use $S_i(-\mathbf1)$. If the vector is nonzero this makes the factor strictly negative. While another zero remains, the vector stays unchanged. Thus for $X\ne0$ the first $m$ factors all become nonzero. Denote the result by $(Y,A_1,\ldots,A_m,N)$ and let $A=\prod_{i=1}^m A_i$.

For $X=0$ and a zero among the first $m$ factors, take $o\le m$ in \eqref{originscale} with all $j_i=0$. The unscaled formulas below attain $e_1$ with every factor 1 by the two-factor construction at $A=N=1$, taking all scale inputs 1. For $X=0$ with only the last factor zero, use $Y=0$, $A_i=M_i$ and $N=0$ directly.

\paragraph{The common substitution.}
Omit $T_{kkk}$ by fixing it to 1. Of the remaining triples, those with exactly one, two and three entries among $1,\ldots,m$ give three products of inputs $b,c,D$, respectively. In \eqref{scale} we have
\[
 a=bcD,\qquad \prod_{i\le m} R_i=bc^2D^3,\qquad R_k=b^2c .
\]
The two-factor formulas before the final move have the form
\[
   Y=a Z,\qquad A=bc^2D^3 u,\qquad N=b^2c J,\qquad C(Z)=uJ .
\]
Use the substitutions below to produce $u=\prod_{i\le m}u_i$ along with $Z,J$. Return the vector $aZ$ and the factors $R_1u_1,\ldots,R_m u_m,R_kJ$, followed by the final operations above.

In recovery apply Section~\ref{prodcommon} to $Y,A,N$. Its $b,c,D$ are positive. To obtain the individual $T$'s, at each prime take $\ord_p b$ single copies, $\ord_p c$ pairs and $\ord_p D$ triples from the exponents available in the $A_i$. This is possible since $bc^2D^3\mid A$. Complete a singleton or a pair with copies of position $k$. This realizes the three products simultaneously and leaves the signed targets $u_i=A_i/R_i$. Their product is $u$. Equivalently one can extract the copies successively by gcd and refine the resulting lists by gcd to match equal factors. When $Y=0$ take $b=c=D=1$ throughout.

\subsection{Four or more cubes}\label{splitseed}
In the table in Section~\ref{prodcommon}, denote the row number by $\epsilon\in\{1,3,9\}$. Choose fixed positive integers $c_i$ of product $\epsilon$. Replace the single free $H$ by $\prod_{i\le m}H_i$ and set
\[
 u_i=c_i H_i .
\]
All the seed and vector inputs stay unchanged. Thus $u=\epsilon H$ as required. In recovery distribute the at most two copies of 3 in $\epsilon$ over the positions where they occur in the $u_i$. This is possible even when two different positions each supply a single 3. Take $H_i=u_i/c_i$ and use the same seed and correction as for the aggregate modulus. Since $A\ne0$, the last factor is forced. For $Y=0$ take the first row and $U=w=0$.

With $s_n=11,9,2n+7$ for $n=4,5,\ge6$, respectively, this uses
\[
                     (L-1)+m+n+s_n
\]
free inputs. In particular the passage from two factors to three costs seven inputs for every $n\ge4$.

\subsection{Two cubes}\label{splitnorm}
Use the pair formula of Section~\ref{prodsmall}. In the ring $\Z[\omega]$, $\omega^2+\omega+1=0$, identify $(x,y)$ with $x+y\omega$. Multiplication is given by
\[
 (x,y)(r,s)=(xr-ys,xs+yr-ys),\qquad Q(x,y)=x^2-xy+y^2 .
\]
For fixed $\epsilon\in\{1,3\}$ and fixed positive $c_i$ of product $\epsilon^2$ use free pairs $E_i$ and scalars $H_i$. Substitute
\[
 E=\prod_{i\le m}E_i,\quad v_0=\prod_{i\le m}H_i,\quad
 u_i=c_i Q(E_i)H_i .
\]
The other four inputs are $l,t,W_1,W_2$. Multiplicativity gives $\prod u_i=\epsilon^2 Q(E)v_0$.

In recovery first allocate $\epsilon^2$ and then the positive norm $d=Q(E)$ among the remaining absolute values. This gives $c_i$ and $d_i>0$ with $c_i d_i\mid u_i$ and $\prod d_i=d$. Set $H_i=u_i/(c_i d_i)$. We must split the actual recovered pair $E$, including its unit. Section~\ref{prodsmall} gives $E$ primitive since $E_2$ is a unit modulo $d$ (here the subscript 2 denotes the second coordinate).

For any divisor $e>1$ of the current norm, write the current pair as $(x,y)$. Its primitivity implies $y$ is a unit modulo $e$. Apply the same lattice reduction as in Section~\ref{prodsmall} to find a pair $F$ of norm $e$ parallel to $(x,y)$ modulo $e$. Then $(x+y\omega)\overline F$ is zero modulo $e$ in both coordinates, by parallelism and $e\mid Q(x,y)$. Division by $F$ is therefore integral. The quotient is primitive, since a rational prime dividing both its coordinates would divide both original coordinates. Repeat with $e=d_i$, using 1 for $e=1$, and place the entire remaining pair in the last position. This recovers the pair input exactly. The count is $(L-1)+3m+4=L+3k$.

\section{Three cubes with several ordered factors}\label{manythree}
Here $n=3$ and $k\ge3$. Write $[U,h,J]$ for $C(U)=hJ$ as in Section~\ref{tripleprod}. We combine several copies of the single map of Theorem~\ref{compactthm}. Shared powers of 3 will be assigned to a separate block.

\subsection{A congruence block at 3}\label{threepower}
\begin{lem}\label{powerblock}
For every fixed $s\ge2$ there are three polynomial maps in three integers returning $[R,3^s,J_0]$. Their first components cover modulo $3^s$ every vector $P$ with $3^s\mid C(P)$ and $P\not\equiv0\bmod3$.
\end{lem}
\begin{proof}
Take free $x,u,v$. Put
\[
 f(t)=3(t^2-t^3-u^3),\quad t_0=0,\quad t_{j+1}=f(t_j),\quad
 z=t_{s-2}+3^{s-2}v .
\]
Use any fixed cyclic rotation of $R=(x,x(-1+3z),3xu)$. Then
\[
 C(R)=9x^3(z-f(z)),\qquad
 f(t)-f(y)=3(t-y)(t+y-t^2-ty-y^2).
\]
Thus $t_j-f(t_j)$ is divisible coefficientwise by $3^j$, and $z-f(z)$ by $3^{s-2}$. For explicit evaluation start with $q_0=3u^3$ and set
\[
 q_{j+1}=q_j(t_j+t_{j+1}-t_j^2-t_jt_{j+1}-t_{j+1}^2).
\]
Then $t_j-f(t_j)=3^j q_j$. With $t=t_{s-2}$ return
\[
 J_0=x^3\{q_{s-2}+v[1-3(z+t-z^2-zt-t^2)]\}.
\]

Cubes modulo 9 belong to $\{0,1,-1\}$. Rotate a prescribed primitive class to $(a,b,c)$ with $3\mid c$ and $a,b$ opposite units modulo 3. Take $x=a$ and choose
\[
 u\equiv(c/3)a^{-1},\qquad z_*\equiv (1+ba^{-1})/3\pmod{3^{s-1}},
\]
where the inverse in the second expression is first taken modulo $3^s$. The cubic congruence gives $z_*\equiv f(z_*)\bmod 3^{s-2}$. From the difference identity, $t_j\equiv z_*\bmod 3^j$ for $0\le j\le s-2$, by induction. Choose $v$ to match the last digit of $z_*$ modulo $3^{s-1}$. Undoing the rotation gives the claim.
\end{proof}

\subsection{The forward maps}\label{threeforward}
Fix $I\subseteq\{1,\ldots,m\}$ of size $s=0$ or $s\ge2$. Write $D_0=3^s$. For $s=0$ start with $[0,1,0]$. Otherwise start with a block from Lemma~\ref{powerblock}. In either case write it as $[R,D_0,J_0]$. Take $m$ independent single-map outputs $[U_i,h_i,J_i]$ from Theorem~\ref{compactthm} and combine them with this initial block by $*$ of Section~\ref{tripleprod}. With $H=\prod_i h_i$ and $H_i=\prod_{j\ne i}h_j$ the result is
\begin{equation}\label{joinmany}
 [Y,D_0 H,N],\qquad Y=H R+D_0\sum_{i=1}^m H_i U_i .
\end{equation}
Use $D_i=3h_i$ for $i\in I$, $D_i=h_i$ elsewhere among $1,\ldots,m$, and $D_k=N$. On this tuple apply $S_m(v_m),\ldots,S_1(v_1)$ in that order with independent free three-vectors, then apply the full scale \eqref{scale}. Each operation is polynomial even if some $h_i$ vanish.

The empty label uses $L+64m$ integers. Each other label and rotation uses $L+64m+3$. There are $1+3(2^m-1-m)$ choices. In particular $m=2$ gives four maps.

\subsection{Separating the common primes}\label{separate}
We now construct a preimage. If $X=0$, use \eqref{originscale} and start from $e_1$ with all factors 1. Otherwise first remove $g=\gcd_j X_j$ by Section~\ref{alloc}, giving a primitive vector $Z$ with residual factors $D_i$. At a zero position used to absorb $g^3$, take the residual factor zero. In both cases the starting vector is primitive.

Visit $i=1,\ldots,m$ and apply one move $S_i(w_i)$ at each step, with the current vector still denoted by $Z$. We will make the first $m$ factors nonzero, with no common prime between any two of them except possibly 3. If two or more are divisible by 3, each such factor will have order exactly one at 3.

\paragraph{Invariant.}
No prime divides all three coordinates and two factors in different positions. This holds initially. If it failed after a move, at least one of those factors would be unchanged. Hence $p\mid P_i$ and the vector would be unchanged modulo $p$. All its coordinates would already vanish modulo $p$, so \eqref{kmove} would also leave the changed factor fixed modulo $p$, a contradiction.

\paragraph{Case $P_i=0$.}
Every previous move also had zero complementary product. Indeed once a move has $P_i\ne0$ and its new factor is nonzero, all factors are nonzero and will remain so. Thus the current vector is still primitive. In \eqref{kmove} the increment is $3B(Z,w_i)$, whose possible values are all multiples of 3 since the squared coordinates have gcd one. Choose the new factor to be the member of $\{1,-1,3\}$ congruent to the old one modulo 3.

\paragraph{Case $P_i\ne0$.}
At each prime $p\ne3$ dividing any other factor among the first $m$ we have
\[
       D'_i\equiv D_i+3B(Z,w_i)\pmod p.
\]
If $p\nmid D_i$ take $w_i\equiv0\bmod p$. Otherwise the invariant supplies a unit coordinate of $Z$, and we can make $D'_i$ nonzero modulo $p$.

If 3 divides both $D_i$ and another of the first $m$ factors, then
\[
       D'_i/3\equiv D_i/3+B(Z,w_i)\pmod3,
\]
since $3\mid P_i$. Make this a unit in the same way. In all other cases take $w_i\equiv0\bmod3$. Thus divisibility by 3 is preserved at every position. Combine the conditions by the Chinese remainder theorem. To avoid $D'_i=0$, vary the first component by multiples of the common modulus. As a polynomial in that component $D'_i$ has leading coefficient $P_i^2\ne0$. Each later move checks all previously visited positions as well, proving the stated separation.

\subsection{Recovering the vector and the last factor}\label{manyinverse}
Call the transformed vector $Y$. If at most one of $D_1,\ldots,D_m$ is divisible by 3 take $I=\varnothing$. Otherwise take all such positions for $I$. Recover $h_i$ by removing one 3 exactly at these positions. The $h_i$ are nonzero, pairwise coprime and coprime to $D_0$. If $s>0$, the invariant gives $Y\not\equiv0\bmod3$. Use Lemma~\ref{powerblock} to realize $R\equiv H^{-1}Y\bmod D_0$. For $s=0$ take $R=0$. Set
\[
                          Y_*=(Y-HR)/D_0 .
\]
Then $h_i\mid C(Y_*)$ since $D_0Y_*\equiv Y\bmod h_i$.

For each $i$ choose $U_i\equiv H_i^{-1}Y_*\bmod |h_i|$, taking any vector at modulus 1. The difference $Y_*-\sum_i H_iU_i$ is a multiple $HW$ of $H$ componentwise by pairwise coprimality. Replace $U_1$ by $U_1+h_1 W$. This preserves the residues and makes the sum equal to $Y_*$ exactly. Since $h_i\mid C(U_i)$, Theorem~\ref{compactthm} supplies all the requested blocks $[U_i,h_i,C(U_i)/h_i]$. Now \eqref{joinmany} gives precisely $Y$. Its second component $D_0H$ is nonzero, so the remaining factor is forced to be $D_k$. Take $v_i=-w_i$ in reverse order and restore the scale. This proves Theorem~\ref{allproducts} for the last remaining case.

\paragraph{Example with two equal factors.}
Start at $(1,2,3)$ with factors $(6,6,1)$. The move $S_1(0,0,-1)$ gives $(1,2,-3)$ and $(-3,6,1)$. Thus $(h_1,h_2)=(-1,2)$ and $D_0=9$. In Lemma~\ref{powerblock}, $(x,u,v)=(4,2,1)$ gives $R=(4,8,24)$ and $J_0=1600$. Now $Y_*=(1,2,5)$. Use the two blocks
\[
 [(0,0,0),-1,0],\qquad [(-1,-2,-5),2,-67].
\]
Formula~\eqref{joinmany} gives $-2R+9(1,2,5)=(1,2,-3)$ and last factor 1. The inverse move restores both sixes. For comparison, at $k=4$ the target $(1,-1,3)$ with factors $(3,3,3,1)$ uses $s=3$, $h_i=1$ and the unrotated block $(x,u,v)=(1,1,1)$, which gives $R=(1,-1,3)$.

\paragraph{All 141 inputs for the repeated-factor example.}
Use $I=\{1,2\}$ and the identity rotation at $s=2$. In the notation of Section~\ref{wit18}, let $I_0$ denote the neutral 18-tuple and put
\[
 I_2=(1,1,3,1,1,-2,\ 3,2,\ -1,-6,5,1,\ -3,1,-471,\ 0,1,\ -1).
\]
The compressed block gives $[(7,2,3),2,189]$ at $I_2$. Concatenating the inputs as in Section~\ref{merge18}, use the following two 61-tuples, in order.
\[
 \begin{aligned}
  & (I_0,I_0,I_0,\ -1,1,1,\ 0,0,0,\ 0),\\
  & (I_2,I_0,I_0,\ \phantom{-}1,1,1,\ -4,-2,-4,\ 0).
 \end{aligned}
\]
For the second tuple, $(7,2,3)+2(-4,-2,-4)=(-1,-2,-5)$. The remaining inputs are $(x,u,v)=(4,2,1)$, $v_1=(0,0,1)$, $v_2=(0,0,0)$ and all ten $T_\tau=1$. Thus the count is $122+3+6+10=141$. As a further check, changing only $T_{112}$ to 2 multiplies the vector by 2 and the factors by $4,2,1$ respectively, giving
\[
                      2^3+4^3+6^3=24\cdot12\cdot1 .
\]

\clearpage
\phantomsection\label{status}
\addcontentsline{toc}{section}{Verification and acknowledgements}
\section*{Verification and acknowledgements}

\paragraph{What must be checked.}
For each family there are two distinct claims. First, the displayed expressions after the fixed substitutions are integer polynomials and satisfy the cubic identity on every input. Second, each integral target occurs with its prescribed coordinates and scale. The latter claim uses the recovery arguments. Tests of individual parameter tuples alone establish neither claim in general.

\paragraph{Local calculations.}
For $n\ge6$, Section~\ref{prod6local} uses \cite[Theorem~32]{zeros}. Its small-prime verification can be reproduced from the \href{https://mandolin.github.io/mandolin-maths-base/multicubes/product/section17-v1.11.zip}{local archive} by compiling \texttt{verify.cpp} with C++17 and passing \texttt{centers.txt} on standard input. The factorization-free formulas of Section~\ref{alternatives} are illustrated in the \href{https://mandolin.github.io/mandolin-maths-base/multicubes/product/}{earlier calculator}.

\paragraph{Product computations.}
Section~\ref{prodfive} uses a separate finite check. In the \href{https://mandolin.github.io/mandolin-maths-base/multicubes/products/products-v1.0.zip}{general product archive}, run \texttt{verify5.py} with assertions enabled. The $165$-input construction is documented in the \href{https://mandolin.github.io/mandolin-maths-base/multicubes/products/products-v1.1.zip}{three-entry archive}. The files \texttt{test21.cjs} and \texttt{verify21.py} test the construction and replay its witnesses. Section~\ref{compact54} gives the compressed maps and a numerical certificate. The \href{https://mandolin.github.io/mandolin-maths-base/multicubes/products/?case=14\&v=2.0}{unified calculator} implements both the two-factor and the several-factor formulas. The \href{https://github.com/mandolin/mandolin-maths-base/blob/9ea3ef8e5054b4ad396bdd0c0e5576524db2f7c0/multicubes/products/index.html}{versioned source} fixes the implementation used here. Its browser interface accepts $1\le n\le120$ and $2\le k\le120$. These are implementation limits. A stopped search or a resource limit has no bearing on existence. The proofs do not require the website.

\paragraph{Several factors.}
The example in Section~\ref{manyinverse} specifies every free input. Its factor order can be checked before and after changing a scale input. As a separate finite check, for $s=2,3,4$ enumerate $1\le x<3^s$ with $3\nmid x$, $0\le u<3^{s-1}$, $0\le v<3$ and the three rotations in Lemma~\ref{powerblock}. Reduce the outputs componentwise modulo $3^s$ and compare the resulting set with all triples in $[0,3^s)^3$ having a unit coordinate and cube sum divisible by $3^s$. Both sets agree at each precision. Their sizes are $162$, $1458$ and $13122$, respectively. The argument for arbitrary $s$ is the proof of the lemma.

\paragraph{Earlier versions.}
This paper combines and revises the author's
\href{https://mandolin.github.io/mandolin-maths-base/multicubes/products/products-v1.0.pdf}{general product construction (v1.0)} and
\href{https://mandolin.github.io/mandolin-maths-base/multicubes/products/products-v1.1.pdf}{three-cube supplement (v1.1)}. The supplement gives the $165$-input maps. Section~\ref{compact54} introduces the $18$-input block, the $43$-input maps and the single $61$-input map. Sections~\ref{manytools}--\ref{manythree} extend the formulas to any fixed number of factors. Throughout this paper citations to the author's zero-sum work refer to the stable version in \cite{zeros}.

\paragraph{AI assistance and status.}
OpenAI ChatGPT and Codex were used extensively in developing the constructions and proofs, searching the literature, writing and testing programs, and drafting and revising the manuscript. The complete arguments await independent review. No formal verification of this manuscript is claimed.

\clearpage
\phantomsection\label{bib}
\addcontentsline{toc}{section}{References}
\begingroup
\fontsize{10.35}{12.55}\selectfont

\endgroup
\end{document}